\documentclass[oldkeywords]{aomart}
\usepackage{amssymb,mathtools}\usepackage[expansion=false]{microtype}
\hypersetup{hidelinks,pdfauthor={Anthony Andiles},
  pdftitle={Mean Cartier ranks and arithmetic independence of abelian periods},
  pdfsubject={Arithmetic geometry and algebraic differential equations}}
\doinumber{}
\copyrightnote{Anthony Andiles, 2027. Licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\fancypagestyle{firstpage}{%
  \fancyhf{}\chead{\scriptsize PREPRINT\quad$\cdot$\quad JANUARY 2027}%
  \cfoot{\footnotesize\thepage}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}\newtheorem{rem}[thm]{Remark}
\newcommand{\bQ}{\mathbf Q}\newcommand{\bZ}{\mathbf Z}
\newcommand{\bC}{\mathbf C}
\newcommand{\bP}{\mathbf P}\newcommand{\bG}{\mathbf G}

\newcommand{\fg}{\mathfrak g}
\newcommand{\fh}{\mathfrak h}\newcommand{\dd}{\mathrm d}
\newcommand{\dR}{\mathrm{dR}}\newcommand{\ad}{\mathrm{ad}}
\newcommand{\Gal}{\operatorname{Gal}}\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rk}{\operatorname{rank}}\newcommand{\GL}{\operatorname{GL}}
\newcommand{\ord}{\operatorname{ord}}\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\HH}{H^1_{\dR}}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\pp}{\frac{\log p}{p}}
\newcommand{\SL}{\operatorname{SL}}
\title[Mean Cartier ranks and abelian periods]{Mean Cartier ranks and arithmetic independence of abelian periods}
\author{Anthony Andiles}
\givenname{Anthony}
\surname{Andiles}
\subject{primary}{matsc2020}{14K15}
\subject{secondary}{matsc2020}{14F40}
\subject{secondary}{matsc2020}{14J28}

\begin{document}
\begin{abstract}
Let $P$ be a normalized horizontal matrix for the first cohomology
of an abelian scheme, and let $Y$ be a tuple of formal power series
at a prescribed point. If adjoining $Y$ and its derivatives lowers the
transcendence degree of $P$ over algebraic germs, then a coefficient
of $Y$ of degree at most $Bp$ fails to be $p$-integral for a set of
primes of positive lower density. The integer $B$ is independent of
$Y$. We also give a lower bound for the logarithmically weighted
frequency in terms of the absolute rank of connected monodromy.
The arithmetic input bounds the mean dimension of the intersection
of a fixed subspace with the Frobenius image in de Rham cohomology.
We prove it by adapting Chen's Taylor determinant method to full
jets. We obtain a sharp elliptic example and extend the result to
variations whose adjoint Hodge structure is of abelian type.
\end{abstract}
\maketitle

\section{Statements and scope}\label{sec:intro}

A single entry of a period matrix can carry very little of the
information in a full basis of horizontal sections. How soon must
its denominators reveal that it is transcendental? More generally,
suppose a formal observation $Y$ explains even one algebraic
dependence among periods that were independent over algebraic
functions. We will bound the degree at which primes first occur in
the denominators of $Y$. The argument uses a mean rank inequality
on a single abelian variety. We begin with that inequality.

\subsection{The mean intersection inequality}
Let $A/K$ be an abelian variety of dimension $g$ over a number field.
Write $H=\HH(A/K)$. At a finite place $v$ of good reduction, above
an unramified rational prime $p$, write $C_v\subset H_v$ for the image
of pullback by relative Frobenius on degree-one de Rham cohomology
of the special fiber. Here a subscript $v$ on a vector space or
subspace means reduction using a fixed model. All but finitely many
rational primes are independent of the choices. The subspace $C_v$
has dimension $g$. Put
\[
  m_v=\frac{[K_v:\bQ_p]}{[K:\bQ]},\qquad
  d_p(U)=\sum_{v\mid p}m_v\dim(U_v\cap C_v).
\]
Each rational prime has total weight one before multiplication by
$(\log p)/p$. A finite extension of $K$ preserves these averages
outside a finite set by base change and the local degree formula.
In all prime sums one can omit any fixed finite set, changing the
bounded errors.
\begin{thm}[Mean intersection]\label{thm:rank}
For every $K$-subspace $U\subset H$, uniformly for real $X\ge 2$ and
$1\le D\le X^{1/3}$,
\begin{equation}\label{eq:mainrank}
 \sum_{X/D<p\le X}\pp\,d_p(U)
 \ \le\ \frac{\dim U}{2}\log D + O_{A,K,U}(1).
\end{equation}
\end{thm}
In particular the corresponding upper limit for all primes through
$X$, after division by $\log X$, is at most $\dim U/2$. Indeed the
successive upper endpoints $X,X^{2/3},X^{(2/3)^2},\dots$ give
error $O(1+\log\log X)$ down to a bounded endpoint. Equality is
attained for $U=H$. Taking $U=F^1H$, the rank of the projection
$C_v\to H_v/F^1$ is the rank of the Hasse--Witt operator. Thus its
weighted sum on the stated intervals is at least $(g/2)\log D-O(1)$. This concerns the first operator, whose rank can
exceed its stable rank.

\subsection{Independence over a differential field}
Let $k\subset\bC$ be finitely generated over $\bQ$, let $S/k$ be
smooth and geometrically connected and fix $s\in S(k)$. Choose
\'etale parameters $t=(t_1,\ldots,t_d)$ over $k$ centered at $s$.
For a polarized abelian scheme $\mathcal A\to S$, write $P(t)$ for
the fundamental horizontal matrix with $P(0)=1$ of the Gauss--Manin
connection on $\HH(\mathcal A/S)$ in an algebraic frame over $k$
regular at $s$. Enlarge $k$ for these data before forming any
fields below. Let $G$ be the identity component of the Zariski
closure of geometric monodromy in the rational Betti representation.
Write $n=\rk_{\overline{\bQ}}G$ for its absolute rank.
Put
\[
  \mathcal B=\overline k(t)^{\rm alg}\cap
  \Frac(\overline k[[t]]),
\]
meaning all elements of the displayed fraction field algebraic over
$\overline k(t)$. The derivations are the $d$ partials in $t$.
For a finite regular tuple $Y\in k[[t]]^m$ put
$L=\mathcal B\langle Y\rangle$, adjoining all its derivatives.
We require that the coefficients of $Y$ lie in $R\otimes_\bZ\bQ$
for some fixed finitely generated domain $\bZ\subset R\subset k$.
This holds for normalized solutions of regular algebraic systems by
the Taylor recursion. Enlarging $k$ and $R$ to contain the other
finite data is allowed. Define
\[
 \nu_p(Y;R)=\min\{|\alpha|\ :\ [t^\alpha]Y
                  \notin (R\otimes_\bZ\bZ_{(p)})^m\},
 \qquad \min\varnothing=\infty.
\]
A failure over an enlarged ring implies failure over the original.
We use lower density relative to rational primes.
\begin{thm}[Relative transcendence]\label{thm:relative}
There is an integer $B$ depending only on the pointed variation
and the chosen parameters and frame with the following property.
If
\[
  \trdeg_L L(P)<\dim G,
\]
then the set $\mathcal E(Y)=\{p:\nu_p(Y;R)\le Bp\}$ has positive
lower density. In fact there are $D_0>1$ and $\epsilon>0$, allowed
to depend on $Y$ and the model, such that for all sufficiently large $X$
\[
  \sum_{\substack{X/D_0<p\le X\\p\in\mathcal E(Y)}}\pp\ge\epsilon .
\]
More precisely, $G$ is then nontrivial and semisimple, and
\begin{equation}\label{eq:frequency}
 \liminf_{\substack{1<D\le X\\ \log D\to\infty}}
 \frac1{\log D}\sum_{\substack{X/D<p\le X\\p\in\mathcal E(Y)}}\pp
 \ \ge\ \frac{1}{2n}.
\end{equation}
If Galois fixes each node of the absolute Dynkin diagram of $G$,
including its factor, then, uniformly for $1\le D\le X^{1/3}$,
\begin{equation}\label{eq:half}
 \sum_{\substack{X/D<p\le X\\p\in\mathcal E(Y)}}\pp
          \ \ge\ \tfrac12\log D-O(1).
\end{equation}
Consequently if $\nu_p(Y;R)/p\to\infty$, then
$\trdeg_L L(P)=\dim G$.
\end{thm}

\begin{cor}[Algebraic observations]\label{cor:main}
Suppose $Y$ is algebraic over $\mathcal B(P)$ and at least one
coordinate is transcendental over $\mathcal B$. Then all the
lower bounds of Theorem~\ref{thm:relative} hold with the same $B$.

In particular, consider a regular marked leaf of a smooth algebraic
foliation $\mathcal F$ over a finitely generated domain $R\subset\bC$,
as in \cite[\S2]{LL}. Suppose its normalized graph coordinates are
algebraic over such a period field. If $(s^*\mathcal F)_{\bQ}$ is free
over $R_{\bQ}=R\otimes_{\bZ}\bQ$, algebraicity, integrality and
$\omega(p)$-integrality are equivalent in the sense of
\cite[Conjecture 2.3.1]{LL}. For a general projective tangent module
the equivalence holds locally on the coefficient base, or with the
completed tangent bundle as source. Integrality means the existence
of a presentation.
The construction allows products of abelian schemes, arbitrary
initial values in the coefficient field, and algebraic observations
with ramification in their presentation, provided the observed tuple
is a regular power series.
\end{cor}

Here an integral presentation is defined over $R[1/N]$ for a single
nonzero integer $N$. In the weaker condition one allows prime
denominators beyond cutoffs $g(p)$ with $g(p)/p\to\infty$, using
the completed ring of \cite[Definition 2.2.5]{LL}. We give the
precise comparison with truncation in Section~\ref{sec:par}.
No convergence or differential equation for the auxiliary tuple $Y$
is imposed in Theorem~\ref{thm:relative}. The estimate
\eqref{eq:frequency} includes $D=X$. It gives a weighted lower
frequency, while the fixed interval assertion separately implies
positive lower natural density among primes.

\subsection{The size of the cutoff}
The integer $B$ is obtained from a finite list of tests on the
pointed complex variation. The relevant period map is its projection
to the flag variety for the adjoint of connected monodromy, described
in Section~\ref{sec:tensors}. If this projected map is submersive
at the mark, one may take $B=2$. In fact the same frequency bounds
hold with $p+c_Y$ in place of $2p$ for a constant $c_Y$.
A bound in terms of the orders of Jacobian minors also applies at
ramification points. For the Legendre family after a base change of
order $e$, we exhibit a scalar solution with first failure at
$e(p+1)$ for $p\equiv3\bmod4$ and none for $p\equiv1\bmod4$.
Here $e+1$ is the optimal integer multiplier for the family.

Theorem~\ref{thm:transfer} extends the argument to regular-singular
variations whose monodromy Lie algebra at a Hodge-generic point is
of abelian type. For a polarized K3 family with full orthogonal
connected monodromy and submersive period map this gives
\eqref{eq:half} with $B=2$ for arbitrary strict drops, including
transcendental algebraic observations of the primitive periods.
The arguments here depend on the period field hypothesis.
The question for general nonlinear foliations remains open.

\subsection{Antecedents and method}
The arithmetic argument adapts the multiplicity and determinant
methods of Nakamaye, Bost, Fischler and, most directly, Sihan Chen
\cite{Nakamaye,Bost,Fischler,Chen}. For earlier arithmetic estimates
on formal leaves and restricted powers see also
\cite[Proposition 3.6]{Herblot} and \cite[Theorem 5.1.5]{Tang}.
Chen \cite[\S1.1, Lemma 3.1 and Proposition 3.2]{Chen} uses separate
base and fiber degrees, a Taylor determinant, quadratic growth
at infinity and cancellation in blocks of $p$ derivatives.
Chen attributes the use of separate degrees also to the manuscript
\emph{The half-density bound for absolute Tate morphisms and the
Ogus conjecture for abelian surfaces} (2026), known here only through
reference~[11] of \cite{Chen}. We make no priority claim relative
to that manuscript.

In Chen's setting the dimension of the vector kernel equals
$\dim W$, a distinguished direction in $W$ generates a Zariski
dense analytic subgroup, and subgroup degrees satisfy the bound
in \cite[(3.1)--(3.2)]{Chen}. The upper arithmetic density for
the restricted power of that direction to lie in the reduction
of $W$ is at most one half. Replacing $(\log p)/(p-1)$ by
$(\log p)/p$ costs a bounded total error. Even the global
upper bound for a non-Hodge line on an elliptic curve follows
this way, as explained in Section~\ref{sec:cart}.

Two issues arise for the present application. The kernel that has to
be counted can vary with the place. For instance, in a fixed
two-dimensional space a line of slope $a_p$ can avoid the first
$\lfloor\sqrt p\rfloor$ members of any enumeration of rational
lines after reduction. Every fixed line is then missed eventually,
although the kernel has dimension one at every prime. Also a
global upper density does not control a moving interval with
bounded error. We interpolate \emph{all} Taylor rows through a fixed
order. This permits an independent integral change of basis at
every place. A bound on the vertical degree then controls the entire
cost from primes below the interval. A quotient of the group of
flat line bundles realizes the resulting rank as the codimension
of an arbitrary intersection with $C_v$.

For the geometric problem Lam and Litt already treat cycle classes
\cite[Theorem 3.1.1]{LL} and nonzero initial vectors in positive
symmetric powers for non-isotrivial genus-one families
\cite[Theorem 4.1.1]{LL}. See also their Lemma~4.2.2 for escape
of a fixed class from the conjugate subspace and Proposition~3.3.1
for the use of conjugate initial conditions. Ren's results for K3
families \cite[Theorems 1.1 and 1.3]{Ren} concern the Hodge line
and give a Higgs-field criterion in that setting. We work with a
relative differential field and arbitrary initial data. Earlier
unpublished notes for this project, \emph{Formal leaves and first
denominators} and \emph{Prescribed leaves and elliptic periods}
(especially \S\S17--26 of the latter), contain the finite-loss
argument and the projective and specialization tests in a dense
symplectic case. We include the arguments we need.

A drop in transcendence degree gives a projective line in one
of finitely many representations. We choose jet tests for the
entire list before any specialization. A single number-field
fiber then suffices, regardless of its own monodromy. An integral
projective jet places the line in a least-weight space. When
the projected period map has full generic rank, differentiation
of a projective identity gives a shorter test. A parabolic attached
to the line supplies a fixed filtration. Its successive intersection
dimensions with $C_v$ have an extremal sum at every place above a
prime with a long integral prefix. The mean intersection inequality
bounds the frequency of these primes.
\section{Interpolation in two degrees}\label{sec:inter}
Let $B$ now denote an absolutely simple abelian variety of dimension
$g>0$ in characteristic zero and let
\[
 0\longrightarrow \bG_a^k\longrightarrow E
     \xrightarrow{\pi} B\longrightarrow0
\]
be a commutative vector extension, with $k\ge 1$. Suppose that
$W\subset\Lie E$ maps isomorphically to $\Lie B$ and
\begin{equation}\label{eq:hypJ}
 W+\Lie J=\Lie E\qquad
 \text{for every connected subgroup $J$ surjecting onto $B$}.
\end{equation}
Subgroups are tested over an algebraic closure. Trivialize the torsor
on an affine neighborhood of $0$ in $B$ and write $x$ for affine
coordinates from a projective embedding of $B$, $y$ for the $k$
vector coordinates. Shrinking to a principal open as necessary does
not change the space of polynomials in these coordinates as rational
functions. Write $\mathcal P_{a,b}$ for polynomials of total degrees
at most $a$ in $x$ and $b$ in $y$, restricted to the chart. Thus
\begin{equation}\label{eq:hilbert}
 \dim\mathcal P_{a,b}\asymp (1+a)^g(1+b)^k
\end{equation}
by the Hilbert polynomial and the free fiber coordinates. The jet
$j_T$ is given by all products of at most $T$ invariant derivatives
from a basis of $W$, evaluated at $0$. We include the value itself.

\begin{prop}[Two-degree interpolation]\label{prop:interp}
Let $T\ge1$ be an integer.
Suppose $1\le D\le T^{g/(g+k)}$ and $E_0=T D^{-k/g}$, so $D\le E_0$.
There is a fixed $C$ such that $j_T$ on
$\mathcal P_{\lceil CE_0\rceil,\lceil CD\rceil}$ is onto the
space of all $W$-jets through order $T$.
\end{prop}

\begin{proof}
For the zero estimate we adapt the stabilizer and multiplicity
argument of \cite[Lemma 3.1]{Chen}. See also
\cite[Theorem 1.1, (1.4.1) and \S4]{Nakamaye}. We keep the two
degrees separate throughout. The passage from injection to
interpolation is the translated-functional argument of Fischler
\cite[Proposition 4.1]{Fischler}. We work over an algebraic closure.

\emph{Degrees under addition.}
In our coordinates, addition has the form
\[
  (x,y)+(x',y')=(m(x,x'),\ y+y'+c(x,x')),
\]
where $m,c$ are rational, regular at the pair of origins. There is
a fixed polynomial $Q(x,x')$ nonzero at that pair such that
\[
  Q(x,x')^{a+b} f((x,y)+(x',y'))
\]
is polynomial of bidegree at most $(C_1(a+b),b)$ in each pair for
$f\in\mathcal P_{a,b}$. Increase a constant when necessary.
Expanding in the second argument along $W$ at zero therefore
supplies equations with the same degree bounds for the ideal of
derivatives through \emph{any} finite order on $Q(x,0)\ne0$.
Indeed the multiplication by the denominator is triangular in
derivative order with invertible diagonal. The expansions are made
in characteristic zero, equivalently by the formal exponential.

\emph{Injection.}
For a small fixed $\eta>0$ the map $j_T$ is injective on
$\mathcal P_{a,b}$ with
$a=\lfloor\eta E_0\rfloor$, $b=\lfloor\eta D\rfloor$. It suffices
to prove this for $T$ large and $D\ge 2/\eta$, as only this range
will be needed in the duality argument below. For completeness, if
$b=0$ then projection identifies the jet with the full base jet,
and a nonzero polynomial of degree $a$ has multiplicity at most
$(\deg B)a$ on the smooth base by cutting with general hyperplanes.
For $b\ge1$ the following proof applies without change.

Suppose $0\ne f$ is killed by $j_T$. Put $n=g+k$, $S_0=\lfloor T/n\rfloor$
and let $I_i$ be generated by its $W$-derivatives of orders at most
$iS_0$, for $0\le i\le n$. The Zariski zero germs at the identity are
nested, nonempty, with dimensions between $0$ and $n-1$. Two
successive germs have a common irreducible component $Z$ through
the identity, of maximal local dimension. Work with the closure of
that component in $E$ and with the closure $Z_i$ of the zero set of
$I_i$ on the chosen open. Every derivative through order $S_0$ of
every element of $I_i$ vanishes generically on $Z$, by Leibniz.

Translate the bounded-degree polynomial generators of $I_i$ by
points $z$ in a dense open of $Z$, clearing denominators as above.
The resulting polynomials in the first variable have bidegrees
$(O(a),O(b))$ since $a\ge b$. Their common zero germ at the identity
is the germ of the stabilizer of $Z$. Here are details of the
set-theoretic assertion. Near the identity, for a general $z\in Z$
the addition formula and the chosen equations are defined at $x+z$,
where $x$ now denotes a group point. It suffices to ensure this at
one fixed general $z$ and use openness. Thus vanishing of all the
translated equations is equivalent there to $x+Z\subset Z_i$.
For each component $Y$ of $Z_i$ the condition $x+Z\subset Y$ is
closed, by intersecting translates of $Y$. Only components containing
$Z$ can contribute near the identity, and $Z$ is itself a component.
Inclusion $x+Z\subset Z$ implies equality. The converse for the
polynomial equations follows by density in the translation parameter.
The equations span a finite-dimensional space, so finitely many
suffice.

Let $J$ be the identity component of this stabilizer. It is proper.
At its generic point the translated ideal is primary to the maximal
ideal in the local ring, and its derivatives of orders through $S_0$
along $W$ vanish on $J$. The latter follows first for a general
translating point and a general point of $J$ as their sum is in $Z$,
then by the polynomial identities and Leibniz. If
\[
 r=n-\dim J,\qquad h=g-\dim(W\cap\Lie J),
\]
its colength at that point is at least $\binom{S_0+h}{h}$.
Indeed choose $h$ derivatives with independent normal images and
parameters with dual first derivatives over the generic residue
field. Evaluation of an order-$j$ product on the $j$th graded piece
is linear over that field, since a term differentiating a scalar
lift leaves fewer than $j$ derivatives on the element of order $j$.
The symbol thus evaluates degree-$j$ monomials in the chosen
parameters with a nonzero factorial diagonal. For $j\le S_0$ it
kills both the part of the ideal of order at least $j$ and the
$(j+1)$st power of the maximal ideal. This leaves at least
$\binom{j+h-1}{h-1}$ independent classes in degree $j$.

For the opposite bound, take $r$ general linear combinations cutting
out $J$ as a component at its generic point. These exist by successive
prime avoidance there. Their local intersection multiplicity bounds
the colength above, since a parameter ideal in a smooth local ring is
a complete intersection. If $J$ maps onto $B$, then $h=r$ by
\eqref{eq:hypJ}. Ordinary B\'ezout in the fixed affine embedding
bounds that multiplicity by $O(a^r)$. If $J$ is vertical of dimension
$u$, then $h=g$ and the bound is $O(a^g b^{k-u})$. To see this,
take the closure in $B\times\bP^k$ and use the Segre--Veronese
embedding with line bundle $\mathcal O_B(a)\boxtimes\mathcal O(b)$.
The ambient degree is $\binom{n}{g}\deg(B)a^g b^k$. The equations
homogenize to bounded degree there, and the closure of $J$ has
degree at least $b^u$, since it is a translated linear subspace in
one fiber. In both applications of B\'ezout one may discard
components at each stage away from the generic point under study.
Every retained component drops dimension under the next general
equation. The usual degree inequality for a hypersurface section
then gives the asserted local bound, regardless of components at
infinity. Absolute simplicity exhausts the alternatives.
The inequalities
\[
  a^r\le \eta^r T^r,\qquad
  a^g b^{k-u}\le \eta^{g+k-u}T^g
\]
contradict the lower length bound for a fixed sufficiently small
$\eta$. This proves injection.

\emph{Duality.}
Fix a large integer $M$ and apply injection at order $MT$ with
fiber parameter $D'=M^{g/n}D$ and base parameter $E'_0=M^{g/n}E_0$.
These satisfy the required bounds. Choose $M$ so large that the
two rounded degrees $a',b'$ are positive and comparable with
$\eta E'_0,\eta D'$. The rank at $MT$ on this polynomial space
is at least $c_0 M^g T^g$ by \eqref{eq:hilbert}, with $c_0>0$
independent of $M,T,D$. Suppose a nonzero jet functional $\xi$
of order $m\le T$ annihilates
$\mathcal P_{\lceil CE_0\rceil,\lceil CD\rceil}$. Choose $C$ large
enough in terms of $M$ so that the addition formula for
$\mathcal P_{a',b'}$ lands in these degrees in the first variable.
Apply $\xi$ there and then derivatives with multi-indices
$|\gamma|\le(M-1)T$ in the second variable, at the pair of origins.
Each resulting functional on $W$-jets of order $\le MT$ vanishes
on $\mathcal P_{a',b'}$. Its top symbol is
$Q(0,0)^{a'+b'}\operatorname{symb}(\xi)z^\gamma$ in the polynomial
symbol ring, since terms differentiating the multiplier have lower
order. These symbols are independent within each degree. Thus
the rank is at most
\[
 \binom{MT+g}{g}-\binom{(M-1)T+g}{g}
 \ \ll_g\ M^{g-1}T^g ,
\]
which contradicts the lower bound for large fixed $M$. This proves
the proposition.
\end{proof}

\section{The Taylor determinant and the prime interval}\label{sec:det}
Assume the data of Section~\ref{sec:inter} are defined over a number field.
At good places form the rank
\[
  r_v=\rk\big(W_v^{(p)}\longrightarrow (\Lie E)_v/W_v,\quad
                                      x^{(p)}\mapsto x^{[p]}\bmod W_v\big)
\]
of the linearized restricted power. It is defined by taking the
$p$-fold composition of an invariant derivation in characteristic
$p$. Put $\bar r_p=\sum_{v\mid p}m_v r_v$.

\begin{prop}\label{prop:det}
For $1\le D\le T^{g/(g+k)}$,
\begin{equation}\label{eq:interval}
 \sum_{T/D<p\le T} \pp\,\bar r_p
    \ \ge\ \frac{k}{2}\log D-O(1).
\end{equation}
\end{prop}

\begin{proof}
Take integer $T$ first. Put $Y_0=T/D$, $E_0=T D^{-k/g}$ and use
Proposition~\ref{prop:interp}. Choose monomial columns $f_j$ of
bidegrees at most $(\lceil CE_0\rceil,\lceil CD\rceil)$ giving a
nonsingular square matrix, with \emph{all} rows indexed by
$|\alpha|\le T$. For a fixed basis of invariant derivatives
$\partial_1,\ldots,\partial_g$ of $W$, set
\[
 s=\binom{T+g}{g},\qquad L=\sum_{|\alpha|\le T}|\alpha|
       =\frac{g}{g+1}sT,
\]
\[
 R=\det(\partial^\alpha f_j(0)),\qquad
 \Delta=\frac{R}{\prod_{\alpha}\alpha!}.
\]
Here $\alpha!=\prod\alpha_i!$. We bound $\Delta$ at every place.

\emph{Archimedean estimate.}
At every complex embedding the exponential of $W$ admits homogeneous
coordinates on each polydisc of radius $r\ge1$ with sup norm at
most $\exp(C_2r^2)$ in a fixed projective embedding of a
compactification, with a fixed nonzero value at the center. We
verify the precise version needed. Compactify $E$ to a projective
bundle over $B$ using the action of translations on
$\bG_a^k\subset\bP^k$. Denote the boundary by $H_\infty$.
Multiplication by a fixed positive integer $m$ extends to this
bundle, since locally it is affine on the fibers with linear part
$mI$. Its pullback of the boundary is the boundary with multiplicity
one. Choose a very ample
$\mathcal M=\mathcal O(bH_\infty)\otimes\pi^*\mathcal L$ with
$b>0$ and $\mathcal L$ symmetric and sufficiently ample. The theorem
of the cube on $B$ gives
\[
 [m]^*\mathcal M\otimes\mathcal O\big(b(m^2-1)H_\infty\big)
       \simeq\mathcal M^{m^2}.
\]
In the embedding by $\mathcal M$, for fixed sufficiently large $m$
the padded coordinate sections lift to homogeneous polynomials of
degree $m^2$ by Serre vanishing for the ideal of the embedding.
They have no common zero over $E$. Normalize the polynomial tuple
to fix a chosen lift of the identity. Start with a bounded local
holomorphic lift of the exponential on a fixed small polydisc,
evaluate it at $z/m^a$, and iterate the tuple $a$ times with
$m^a\asymp r$ large enough. The inequality
$\log^+\|F(u)\|\le m^2\log^+\|u\|+O(1)$ for the tuple proves the
estimate on the whole polydisc.

The finitely many functions $1,x_i,y_j$ have homogeneous numerators
with a common homogeneous denominator of fixed degree, nonvanishing
at the identity. Normalize its value on the chosen lift to one.
After multiplying all columns by the same power of this denominator
of exponent $O(E_0)$, the functions on the polydisc are holomorphic
of sup norm at most $\exp(O(E_0r^2))$. This multiplication leaves
$\Delta$ unchanged, since the full jet matrix is multiplied on the
left by a triangular matrix with diagonal one. Cauchy's inequalities
and the determinant expansion give
\[
 \log|\Delta|_\infty
 \le\log(s!)+O(sE_0r^2)-L\log r
 \le -\frac{k}{2g}L\log D+O(L)
 \quad(r=\sqrt{T/E_0}).
\]
These estimates also cover $r=1$. All constants are uniform over
the finitely many embeddings.

\emph{Integral models.}
Spread out the group, chart and derivatives away from finitely
many primes. At good $v$, a basis of the vertical Lie algebra
together with the chosen lifts from $W$ is integral and unimodular.
These invariant derivations act on the integral local ring at the
identity. All columns are integral there. At an excluded finite
place the logarithmic cost of $\Delta$ is $O_v(L)$. Indeed on a fixed
affine neighborhood take finite algebra generators. After clearing a
fixed denominator the derivations send the algebra of generators
over the valuation ring into itself, and the generators may first
be scaled to be integral at the identity. Each application then
costs at most a fixed denominator, the columns cost $O(E_0)$ powers
of a fixed denominator each, and the factorial cost is $O_v(L)$.

\emph{Small primes.}
We adapt the restricted-power cancellation of
\cite[Proposition 3.2]{Chen}, retaining the vertical part of each
operator. Normalize $\ord_v p=1$ and
$\log |x|_v=-\ord_v(x)\log p$. At a good $v\mid p$ with $p\le Y_0$,
write
\[
 \partial_i^p-H_i=V_i+pR_i,
\]
with $H_i$ an integral constant combination of the $\partial_j$,
$V_i$ an integral invariant vertical derivative, and $R_i$ an
operator preserving integral germs. Such choices are possible
because reduction of $\partial_i^p$ is invariant. All operators
commute, as is seen over the fraction field. Replace the raw row
$\partial^\alpha$ by the row
\[
   \prod_i(\partial_i^p-H_i)^{\lfloor\alpha_i/p\rfloor}
                       \partial_i^{\alpha_i\bmod p}.
\]
Only lower orders have been subtracted, hence $R$ is unchanged.
More than $\lceil CD\rceil$ vertical derivatives kill each column
since the local fiber action is translation in the $y$ coordinates.
Commutativity allows the vertical derivatives to act first. Thus
each term costs at least $\sum_i\lfloor\alpha_i/p\rfloor-\lceil CD\rceil$
powers of $p$, even when that lower bound is negative. Consequently
\begin{equation}\label{eq:small}
       \ord_v R\ \ge\ L/p-O(sD).
\end{equation}

\emph{The remaining good primes.}
At $Y_0<p\le T$, choose an integral basis of $W$ at $v$ whose first
$g-r_v$ reductions have restricted powers in $W_v$. The residue
field is perfect. On the full raw rows every homogeneous symmetric
power of the basis change is invertible over the valuation ring.
Hence the determinant valuation is unchanged. For the first
$g-r_v$ derivatives make the preceding row replacement with $V_i=0$,
and leave the others alone. The symmetry of the full index set
in the $g$ directions gives
\begin{equation}\label{eq:large}
 \ord_v R\ \ge\ \sum_{|\alpha|\le T}\sum_{i\le g-r_v}
                 \lfloor\alpha_i/p\rfloor
 \ \ge\ (1-r_v/g)L/p-O(s).
\end{equation}
At $p>T$ the normalized determinant is integral at good places.

\emph{Summation.}
The factorial product has valuation at most $L/(p-1)$.
The difference from $L/p$ contributes $O(L)$ after summing, since
$\sum_p(\log p)/(p(p-1))$ converges. The row errors in
\eqref{eq:small} and \eqref{eq:large} cost
$O(sD Y_0+sT)=O(L)$ by the Chebyshev bound
$\sum_{p\le x}\log p\ll x$. The normalized product formula now gives
\[
 0\le -\frac{k}{2g}L\log D
       +\frac{L}{g}\sum_{T/D<p\le T}\pp\,\bar r_p+O(L).
\]
This proves \eqref{eq:interval}. For real $T$ use $\lfloor T\rfloor$
and decrease $D$ if necessary to the allowed endpoint. The changes
in the two interval endpoints are bounded and the error remains
bounded.
\end{proof}

\section{The group of flat line bundles}\label{sec:cart}
We deduce Theorem~\ref{thm:rank} without a hypothesis on
endomorphisms. It suffices to treat absolutely simple abelian
varieties. Indeed, over a finite extension a product decomposition
up to isogeny gives $H=H_1\oplus H_2$ and
$C_v=C_{1,v}\oplus C_{2,v}$ at all remaining places, by functoriality
and exclusion of the isogeny degree. For $U_1=\operatorname{pr}_1 U$
and $U_2=U\cap H_2$, projection and kernel give
\[
 \dim(U_v\cap C_v)\le
   \dim(U_{1,v}\cap C_{1,v})+\dim(U_{2,v}\cap C_{2,v}).
\]
The dimensions of $U_1,U_2$ add to that of $U$, and the formation
of these spaces commutes with almost all reductions. Apply
Poincar\'e reducibility and induction.

Put $B=A^\vee$ and $F=H^0(A,\Omega^1)$. We recall the standard
description of the universal vector extension
\cite[Appendix B, \S\S B.5--B.6]{BK}. For its relation to the
restricted power compare \cite[\S5]{Oda}, \cite[Lemma 5.2.6]{Tang}
and \cite[\S5.2]{Chen}.
\[
 0\longrightarrow\mathbb V(F)\longrightarrow
 E^\natural=\operatorname{Pic}^{\natural,0}(A)
      \longrightarrow B\longrightarrow0,\qquad
       \Lie E^\natural=H .
\]
It parametrizes rigidified algebraically trivial line bundles with
integrable connection, with tensor product as group law. The tangent
identification sends transitions $1+t a_{ij}$ and local connection
forms $t\omega_i$ modulo $t^2$ to the de Rham cocycle
$(a_{ij},\omega_i)$. The subgroup of changes of connection has
Lie algebra $F$. There is no nonzero homomorphism in characteristic
zero from $E^\natural$ to a vector group. For instance, over $\bC$
the rank-one Riemann--Hilbert correspondence and GAGA identify the
analytic group with $\operatorname{Hom}(H_1(A,\bZ),\bC^*)$.
Here $H_1$ is free and all flat line bundles belong to
$\operatorname{Pic}^0$ since $H^2(A,\bZ)$ is torsion free. The
monodromy map is holomorphic, with invertible differential by
de Rham comparison. The periods of the exponential of this
complex torus $(\bC^*)^{2g}$ span its complex Lie algebra, which
proves the assertion by differentiation.

\begin{lem}\label{lem:pic}
At all good reductions the image of the restricted power on
$\Lie E^\natural$ is precisely $C_v$, and its kernel on the
Frobenius twist is $F_v^{(p)}$.
\end{lem}
\begin{proof}
Spread the rigidified universal bundle with connection, its tensor
product law and the tangent identification over a localization of
the integers of the coefficient field. Only this family and its
first differential are needed on the reductions. In characteristic
$p$, take a formal arc $\gamma(t)$ through the identity with prescribed
tangent $x$. The coefficient of $t^p$ in $h([p]\gamma(t))$ for a
regular germ $h$ is the value at zero of the $p$th iterate of the
invariant derivative attached to $x$. Indeed, in the expansion of
$h(\gamma(t_1)+\cdots+\gamma(t_p))$ cyclic permutations cancel all
terms of total degree $p$ after diagonal restriction except the term
$t_1\cdots t_p$. Its coefficient is the iterated derivative by
invariance. Positive degrees below $p$ vanish in the same way.
Thus the degree-$p$ tangent is $x^{[p]}$.

Taking the $p$th tensor power of a flat line bundle replaces
$1+t a_{ij}+\cdots$ by $1+t^p a_{ij}^p$ through degree $p$ and
kills the connection forms in the tensor frame. This gives precisely
relative Frobenius pullback on degree-one de Rham cohomology.
It kills $F_v^{(p)}$ and is injective on the quotient
$H^1(A_v^{(p)},\mathcal O)$ via the degree-one edge injection of the
conjugate spectral sequence. This also gives $\dim C_v=g$.
\end{proof}

For example, if $g=1$ and $U\ne F$ is a line, the proper connected
subgroups of $E^\natural$ are vertical. Indeed a proper one
surjecting onto $B$ would give a nonzero vector quotient.
Thus a generator of $U$ has Zariski dense exponential. In the notation
of \cite[(3.1)--(3.2)]{Chen} the subgroup degree ratios are bounded by
the ambient degree $O(DE)$ and the codimensions in $U$ are one.
By Lemma~\ref{lem:pic} the restricted power of this generator spans
$C_v$ almost everywhere. Hence \cite[Proposition 3.2]{Chen} already
gives the global upper bound for this line. For a general $U$ we
use the following graph construction.
\begin{proof}[Proof of Theorem~\ref{thm:rank}]
Take $\lambda:H\to H/U\simeq K^k$, where $k=2g-\dim U$.
The cases $g=0$ or $k=0$ follow immediately using
$\sum_{p\le x}(\log p)/p=\log x+O(1)$. Otherwise assume absolute
simplicity as above. Form the quotient
\[
 E=(E^\natural\times\bG_a^k)/
                  \{(f,\lambda f):f\in\mathbb V(F)\}.
\]
It is a vector extension of $B$ with vertical group $\bG_a^k$.
The map $(x,y)\mapsto (x\bmod F,y-\lambda x)$ identifies its Lie
algebra with $(H/F)\oplus K^k$. Let $W$ be the first summand, the
image of the graph of $\lambda$. For a connected algebraic subgroup
$J$ mapping onto $B$, the quotient $E/J$ is a vector group since it
is a quotient of the vertical group in characteristic zero. The
image of $E^\natural\times0$ must lie in $J$ by the preceding
no-homomorphism assertion. Its Lie algebra projects onto $K^k$
in the chosen coordinates. This is \eqref{eq:hypJ}.

The additive group has zero restricted power. Hence the restricted
power of the class of $(x,\lambda x)$, projected modulo $W$, is
$-\lambda(x^{[p]})$ after reduction. Lemma~\ref{lem:pic} gives
\[
         r_v=\dim\lambda_v(C_v)=g-\dim(U_v\cap C_v).
\]
All quotient and tangent identifications spread away from finitely
many primes. Proposition~\ref{prop:det} applies for $D\le X^{1/3}$
since $k\le2g$. Subtracting its bound from $g\log D+O(1)$ proves
\eqref{eq:mainrank}.
\end{proof}

\begin{rem}[Sharpness on a proper subspace]
For $y^2=x^3-x$ over $\bQ$, take $U=F$. At an odd prime the
Hasse--Witt operator vanishes precisely for $p\equiv3\bmod4$.
Indeed, writing $m=(p-1)/2$, Cartier on $\dd x/y$ extracts the
coefficient of $x^{p-1}$ in $x^m(x^2-1)^m$. Factor out $y^{-p}$
and use the Cartier rule on $x^j\dd x$. Only $j=p-1$ contributes.
The coefficient is zero for odd $m$, and a signed
$\binom m{m/2}$ for even $m$. Duality with Frobenius on
$H^1(\mathcal O)$ gives the assertion. Thus $\dim(U_v\cap C_v)$
is one exactly in the first case, giving global mean $1/2$.
\end{rem}
\section{From a loss of dimension to one projective line}
\label{sec:pv}
We prove Theorem~\ref{thm:relative} in the remaining sections.
We may extend the constants to $\bC$. A loss of transcendence degree
persists, since algebraic dependencies persist upon extension.
In this part take $\mathcal B$ to be the elements of
$\Frac(\bC[[t]])$ algebraic over $\bC(t)$ and again set
$L=\mathcal B\langle Y\rangle$. The common constants of the
partial derivations are precisely $\bC$, as is seen by successive
Laurent series expansion. Only finitely many complex constants will
enter the arithmetic argument. The order of a nonzero series is its least total degree.

\begin{lem}[Finite loss]\label{lem:loss}
Suppose $f\in\bC[[t]]$ is algebraic over $L$. After adjoining
finitely many constants to the coefficient ring, there is an integer
$c_f\ge0$ such that $p$-integrality of $Y$ through degree $N$ implies
$p$-integrality of $f$ through degree $N-c_f$ for all sufficiently
large rational primes. The enlarged ring is fixed independently of
$N,p$. All coefficients of $f$ lie in its rationalization.
\end{lem}
\begin{proof}
The field $\mathcal B$ is differential by separability. By transitivity
of algebraicity, after clearing denominators we have
$Q(f)=0$ with $Q$ a polynomial whose coefficients are polynomial
expressions in $t$ and finitely many derivatives of $Y$, with complex
constants, and $Q'(f)\ne0$. Let $b$ bound the derivative orders, $e$
be the order of $Q'(f)$, and $A_e$ its initial term. Include the
constants, the coefficients of $f$ through degree $e$, those of
$A_e$ and the inverse of its leading coefficient for a fixed monomial
order in the enlargement. For $n>e$, the degree-$n$ homogeneous part
$f_n$ is given by
\[
  A_e f_n=-[Q(f_{<n})]_{n+e}.
\]
Indeed the quadratic error starts in degree $2n>n+e$. Division by
$A_e$ is exact over the field, and ordinary leading term division
uses only the inverse just adjoined. Induction proves the assertion
with $c_f=e+b$, enlarging the finite ring if needed for fixed low
orders. The same recursion over its rationalization gives all
coefficients. In particular fixed algebraic regular germs have
integral coefficients at every degree away from a fixed finite
set after this enlargement.
\end{proof}

Here and below we use algebraic frames over an \'etale neighborhood,
so all changes and their inverses are regular algebraic germs.
We construct such a frame in Section~\ref{sec:tensors} for which
$P(0)=1$ and $P(t)\in G$. The differential fields generated by $P$
over $\mathcal B$ and $L$ are unaffected by this change. We give
the group extraction now in that frame.

\begin{lem}\label{lem:sub}
In a frame as above the group of differential automorphisms of
$L(P)$ over $L$ acts by $P\mapsto Ph$ for a closed algebraic
subgroup $H'\subset G_{\bC}$ of dimension $\trdeg_L L(P)$.
The fixed field is $L$.
\end{lem}
\begin{proof}
Put $R'=L[P,\det(P)^{-1}]$ and $F'=\Frac R'$. In
$F'\otimes_L R'$ the matrix $Z=(P^{-1}\otimes1)(1\otimes P)$
is horizontal. Its entries and inverse determinant generate the
algebra over $F'$. Their relation ideal over $F'$ is defined over
$\bC$. Indeed in each bounded polynomial degree, with inverse
determinant as one extra variable, take a reduced echelon basis
of the space of relations. Differentiating a row gives a relation
with zero pivot coefficients, hence zero. This proves descent.
The algebra is reduced by geometric reducedness in characteristic
zero. We obtain
$F'\otimes_L R'=F'\otimes_{\bC}\bC[H']$ for a reduced closed
subvariety of $\GL$ contained in $G$, since $Z$ takes values in $G$.
Each complex point $h$ gives a map $P\mapsto Ph$ preserving every
relation over $L$. It is a surjective endomorphism of the Noetherian
algebra $R'$, hence an automorphism, and respects the derivations.
Conversely every differential automorphism has this form by the
equation for $P$ and the constant field. This proves the subgroup
and dimension assertions. For an invariant $f\in F'$, clearing
the right denominator of $1\otimes f-f\otimes1$ gives zero on
all complex points of $H'$, hence zero by density, also for
coefficients in $F'$ by linear independence over $\bC$. Thus
$1\otimes f=f\otimes1$ in $F'\otimes_L F'$, which gives $f\in L$
by linear algebra.
\end{proof}

We will have $G$ connected semisimple over $\bQ$, and $G_{\ad}$
its adjoint quotient. Put $\fg=\Lie G_{\ad}$. Fix once and for
all decompositions into irreducibles of $\bigwedge^j\fg$ for
$1\le j\le\dim\fg$ over $\overline{\bQ}$. In degree one include
the individual simple ideals.
\begin{lem}\label{lem:line}
If $H'$ is proper there exist a nontrivial irreducible
representation $\rho$ of $G_{\ad}$ on a space $U$ from this finite
list, and $0\ne u\in U_{\bC}$, such that the regular normalized
projective coordinates of $[\rho(P(t))u]$ are algebraic over $L$.
Here the representation on $G$ is via the adjoint quotient.
\end{lem}
\begin{proof}
Let $\fh\subsetneq\fg_{\bC}$ be the Lie algebra of the image of $H'$.
It is proper because the adjoint quotient map has finite kernel
and $G$ is connected.
If $\fh$ is not an ideal, its determinant line in
$\bigwedge^{\dim\fh}\fg$ is $H'$-stable but fails to be $G$-stable,
since its Pl\"ucker point determines $\fh$. Project a generator to
a nontrivial irreducible summand with nonzero projection. Such a
summand exists by complete reducibility. The resulting line is
$H'$-stable. If $\fh$ is an ideal, some simple ideal is missing and
the connected component of $H'$ acts trivially on that summand
of $\fg$. Any line there has finite $H'$-orbit. In both cases
divide $\rho(P(t))u$ by a component nonzero at zero. The ratios have
finite orbit under the automorphisms of Lemma~\ref{lem:sub}, so
are algebraic over the fixed field.
\end{proof}

\section{Generic tensors at the prescribed point}
\label{sec:tensors}
Let $V=H^1_B(\mathcal A_s,\bQ)$ be the Betti fiber. Denote by
$M\subset\GL(V)$ the generic Mumford--Tate group transported to that
fiber in a flat frame. We specify the classical geometric inputs
to the proof.

\subsection{Groups and the Hodge class of cocharacters}
At a very general point of the universal covering, every rational
Hodge tensor of the fiber is Hodge throughout the covering. Indeed
there are countably many rational tensors, and their Hodge conditions
of weight zero are analytic closed conditions given by $F^0$.
Choose the point outside all the proper such loci. In particular
the generic defining tensors are still Hodge at $s$, even if extra
ones appear there. By Andr\'e's normality theorem and semisimplicity
\cite[\S5, Theorem 1 and Corollary 1]{A92} for the polarized pure
variation, $G$ is connected semisimple and normal in $M^{\rm der}$,
hence in the connected reductive group $M$. Conjugation gives a
rational morphism
\[
                  \pi:M\longrightarrow G_{\ad},
\]
restricting to the quotient on $G$, since the outer automorphism
group of a semisimple group is finite. The simple factors of
$G_{\ad}$ form a Galois-stable subset of those of $M^{\ad}$.

Choose finitely many rational tensors $T_j$ with pointwise stabilizer
$M$ in $\GL(V)$. For the stabilizer assertion one can take a line
defining a reductive subgroup by Chevalley's theorem, choose an
invariant complement, then take the projector onto the line.
Rational representations of $\GL(V)$ occur in finite sums of tensor
constructions on $V,V^\vee$ in characteristic zero. Components of
the projector give such a list. For $M$ the invariant components
are balanced, with as many $V$ as $V^\vee$, since $M$ contains the
scalars. They are Hodge tensors by the definition of $M$.

Use the convention that a Hodge cocharacter has weights $1,0$ on
$V_{\bC}$ with weight-one plane $F^1$. In a Betti trivialization
the actual cocharacters belong to $M_{\bC}$ and their conjugacy class
is constant. Indeed they vary continuously and there are only finitely
many possible classes with these weights on a faithful representation,
by restriction to a maximal torus. The corresponding semisimple
adjoint orbits of the differentials are closed. Fix a representative
$\mu$ in a torus over $\overline{\bQ}$ of this generic class.
For a cocharacter $\lambda$ let $V_j(\lambda)$ be its weight-$j$
space.

For each geometric simple factor of $G_{\ad}$ some Galois
conjugate of $\mu$ has nonzero projection to that factor via $\pi$.
Otherwise the product of its Galois orbit would give a nontrivial
rational quotient of $M$ on which the Hodge cocharacter is trivial.
Its complex conjugate would also be trivial there, placing the entire
Hodge homomorphism in a proper rational kernel, contrary to the
minimality of $M$. Fix a finite Galois field $K_0/\bQ$ defining the
simple factors, the cocharacter and all representations and
projectors needed in the finite list of Lemma~\ref{lem:line}.

\subsection{Algebraic frames through the mark}
Let $c:V_{\bC}\to\HH(\mathcal A_s)_{\bC}$ be comparison. Choose
a complex frame $b$ with $bT_j=cT_j$ and
$bV_1(\mu)=F^1_s$. It exists by the conjugacy just proved, since
$c^{-1}b$ may be chosen in $M(\bC)$. Thus
$bGb^{-1}=cGc^{-1}$. Choose further tensors $S_a$ defining $G$
pointwise by the same projector construction. The images under
$b$ of the combined list $(T_j,S_a)$
are fixed by connected monodromy. Flat transport of each is an
algebraic germ. Here one can pass to a finite \'etale cover killing
the finite monodromy orbit. The transported tensor becomes a
single-valued horizontal section of a regular singular algebraic
connection. Algebraicity follows from the regular singular
Riemann--Hilbert correspondence
\cite[II, Theorems 5.9 and 7.9]{Deligne}. We will require
crystalline fixation only of the balanced $bT_j$. There is no such
requirement on the additional $bS_a$.

The simultaneous orbit of the tensor list is $\GL(V)/G$.
The transported list takes values there, as is seen in the analytic
germ by parallel transport. The orbit is locally closed, so the same
holds algebraically near the mark. The smooth frame torsor therefore
has a section \'etale locally through $b$. Use this algebraic frame.
The resulting normalized horizontal matrix belongs to $G$ since
it fixes the full tensor list, and the geometric monodromy on the
cover still has connected closure $G$. The Hodge plane in this
frame lies in the $M$-orbit of $V_1(\mu)$, by the comparison in
the flat frame and $G\subset M$. This orbit is closed in the
Grassmannian since the stabilizer is the parabolic preserving the
two-step filtration. An \'etale local section of the smooth orbit
map gives an algebraic germ $m(t)\in M$ with $m(0)=1$ such that
\begin{equation}\label{eq:mu}
   \mu_t=m(t)\mu m(t)^{-1},\qquad F^1_t=V_1(\mu_t).
\end{equation}
The neighborhoods used here retain a finite-index monodromy image.
For a dominant generically finite \'etale chart one may shrink the
base off a proper subvariety to get a finite \'etale map. Loops in
that open already map onto the fundamental group of the original
smooth connected base, and basepoints are changed by a path on
the chart.

\subsection{Finitely many jets before specialization}
For each nontrivial summand $\rho$ chosen above, extend its action
to $M$ through $\pi$. For every $\tau\in\Gal(K_0/\bQ)$, put
$\rho'=\rho^{\tau^{-1}}$, conjugating the matrix coefficients of
the representation. Let $e_{\tau,t}$ be the projector onto the
least weight of $\rho'(\mu_t)$ in the conjugate representation.
The linear map to vector series
\begin{equation}\label{eq:minortest}
        w\longmapsto e_{\tau,t}\,\rho'(P(t))w
\end{equation}
is injective. A zero series would continue as zero along all loops
on the chart on which the frame and $m(t)$ are single-valued.
At the mark the nonzero projector $e_{\tau,0}$ would then kill the
entire monodromy orbit of $w$, which spans the representation if
$w\ne0$ by irreducibility and Zariski density. There is consequently
a finite test order $J_0\ge1$ such that all these maps are
injective through degree $J_0$. For each, retain a nonzero
full-rank minor. If $G=1$ there can be no dimension drop.
In the remaining case we can use $J=J_0$ and set
\begin{equation}\label{eq:cut}
                         B=J+1 .
\end{equation}
Neither the choice of $Y$ nor that of $H'$ or $u$ enters the test.
The following alternative will allow smaller $J$.

\subsection{A test from the projected period map}\label{sec:jets}
Write $\lambda=\pi\mu$ and let $r=\dim\fg_{-1}$ in the grading
of $\fg=\Lie G_{\ad}$ by $\lambda$. Only weights $-1,0,1$ occur,
since $\fg$ is identified with $\Lie G$ inside $\operatorname{End}(V)$.
Opposite weight spaces have equal dimension and $r>0$ by the
Galois-orbit argument above. Denote by $P_\lambda$ the parabolic
of roots nonnegative on $\lambda$. In the flat frame the projected
flag is the coset $h(t)P_\lambda$, where
\begin{equation}\label{eq:bigcell}
 h(t)=\pi(P(t)^{-1}m(t))=\exp X(t)\,a(t),\qquad
 X(t)\in\fg_{-1},\quad a(t)\in P_\lambda .
\end{equation}
Here $h(0)=a(0)=1$, $X(0)=0$, and we used the opposite open cell.
The Lie algebra $\fg_{-1}$ of its unipotent group is abelian
because there is no weight $-2$. In particular this group has
polynomial exponential coordinates in characteristic zero.

Choose a basis $E_1,\ldots,E_r$ of $\fg_{-1}$ over $K_0$,
enlarging $K_0$ if necessary. Write $X=\sum_j X_j E_j$ and
$A=(\partial_i X_j)_{i,j}$, a $d$ by $r$ matrix. Suppose $A$ has
generic rank $r$. Let $s_j$ be the minimum total order of the
nonzero $j$ by $j$ minors, with $s_0=0$. Expanding determinants
along a row shows $s_j\ge s_{j-1}$.

\begin{prop}[Jacobian bound]\label{prop:jet}
With the generic rank hypothesis just stated one may take
\[
                J=1+s_r-s_{r-1},\qquad B=2+s_r-s_{r-1}.
\]
The bounds for primes in Theorem~\ref{thm:relative} hold even
with $\nu_p(Y;R)\le Jp+c_Y$ in the definition of the exceptional
set, for a fixed nonnegative integer $c_Y$. At a submersion
$J=1$ suffices.
\end{prop}

We will prove this using an identity of projective series in
Section~\ref{sec:crys}. For comparison there is a direct bound
on $J_0$ itself. In a conjugate representation $\rho'$ let $e$
be the least-weight projector for $\lambda$. The map
\eqref{eq:minortest} is
\[
 w\longmapsto \rho'(\pi m(t))\,e\,\rho'(a(t)^{-1})
                          \rho'(\exp(-X(t)))w .
\]
The parabolic acts invertibly on the least quotient, so the order
is that of $e\rho'(\exp(-X(t)))w$. Each representation is a
summand of an exterior power of $\fg$, whose weights lie in
$[-r,r]$. Since $\dd\rho'(X)$ lowers weights by one, the latter
expression is polynomial of degree at most $2r$ in $X$.
For $w\ne0$ some component $f(X(t))$ is nonzero by injectivity.
Choose an $r$-minor $\Delta$ of order $s_r$. Its adjugate gives
vector fields $D_j$ with coefficients of order at least $s_{r-1}$
such that
\[
 D_j(f(X(t)))=\Delta(t)\,(\partial_j f)(X(t)).
\]
Passing to a partial derivative therefore loses at most
$1+s_r-s_{r-1}$ in order. At most $2r$ derivatives yield a
nonzero constant, and no intermediate pullback can vanish by the
same identity. This proves $J_0\le 2r(1+s_r-s_{r-1})$ if $J_0$
is chosen minimally. The factor $2r$ disappears in
Proposition~\ref{prop:jet} because only a projective line has
to be tested.
\subsection{One number-field specialization}
Assume now the dimension drop. Take $\rho,u$ from
Lemma~\ref{lem:line} and write $q(t)$ for the normalized projective
vector there, scaling $u$ so that its normalizing component is one.
Fix either the injectivity test $J=J_0$ or the Jacobian test of
Proposition~\ref{prop:jet}. Put
\begin{equation}\label{eq:exception}
       \mathcal E_*=\{p:\nu_p(Y;R)\le Jp+c_Y\},
\end{equation}
where $c_Y$ is a common loss for the entries of $q$ in
Lemma~\ref{lem:loss}. For all large $p$ this is contained, prime
by prime, in $\mathcal E(Y)$, since $B=J+1$. At $p\notin\mathcal E_*$
the vector $q$ is integral through degree $Jp$ over a fixed
enlargement localized at $p$.

We explain why all arithmetic tests can be performed at a single
number-field specialization, without a monodromy specialization
hypothesis. The marked tensors $bT_j$ are Hodge on an abelian
variety. By polarization and K\"unneth they are Tate-twisted
classes on powers of that variety. By Andr\'e's theorem
\cite[Th\'eor\`eme 0.6.2]{A96} they admit finite motivated
expressions. These use algebraic cycles with rational coefficients
on products with smooth projective auxiliary varieties, Lefschetz
involutions, products and proper pushforward. Compare the spreading
argument in \cite[Lemma 6.1]{Chen}. For each irreducible cycle
resolve its source once in characteristic zero by a projective
resolution \cite[Theorem 1.0.2]{Wlo}. Its class is the pushforward
of the unit from this smooth projective source. Spread these sources,
the maps, the polarizations and the identities in de Rham cohomology
giving the tensors $bT_j$. This requires finitely many constants.
After shrinking the parameter scheme all the cohomology bundles in
question are locally free and commute with base change. Cup products
and pullbacks specialize. Pushforwards are adjoint to pullbacks for
the Poincar\'e pairings. Invert the determinants of these pairings
and of the Lefschetz isomorphisms in the chosen frames. The
identities over $\bC$ then hold over the localized domain by
injectivity into $\bC$. The specialized tensors remain rational
Hodge classes, since each of these operations respects the Hodge
structures with the indicated twists.

Also spread the family, $s$, the \'etale charts, $b$, $m(t)$,
the frame identities, an order in $K_0$, $u$, the finitely many minors and
the constants of Lemma~\ref{lem:loss}, inverting the selected minors.
In the Jacobian test keep the coefficients of \eqref{eq:bigcell}
through degree $\max(J,s_r+1)$, preserving a nonzero initial
coefficient of the selected $r$-minor $\Delta$ as a unit. The
lower-order vanishings of all minors are polynomial identities
in this finite data.
All these data and $R$ lie in a single finitely generated subring
$R_1\subset\bC$ with the specified localizations. All coefficients
of the regular algebraic germs and their inverses where needed lie
in $R_1\otimes\bQ$, by implicit solution or Lemma~\ref{lem:loss}.
The horizontal matrix and normalized ratios have the same property
by the differential recursion and unit division. Thus the identities
$P\in G$, \eqref{eq:mu} and the identity defining $q$ survive
coefficientwise under any specialization of this ring in
characteristic zero. Choose one closed point of
$\operatorname{Spec}(R_1\otimes\bQ)$ and enlarge its residue field
to a finite Galois number field $K$ containing $K_0$, identifying
$K_0$ with its chosen copy. The specialization maps $R_1$ into
the integers of $K$ away from finitely many places by finite
generation. Hence if $p\notin\mathcal E_*$ and $p$ is large,
\begin{equation}\label{eq:qgood}
  q(t)\bmod (t)^{Jp+1}\quad\text{is integral at every }v\mid p .
\end{equation}
Only the finite tests and the specialized identities just described
will be used. We retain the same notation for the specialized data.

The remaining geometric input is the absolute Tate property of
rational Hodge classes on abelian varieties
\cite[\S4, Theorem 4.14]{Ogus},
\cite[Definition 2.1.1 and Theorem 2.1.6]{Tang}. After one finite
extension the balanced marked tensors $bT_j$ defining $M$ are fixed
by the single semilinear crystalline $p$-Frobenius at every remaining
place. The residue-degree iterate alone would not suffice.
For the motivated expressions above this also follows directly.
Cycle classes of codimension $a$ transform by $p^a$, and a Lefschetz
involution on degree $i$ of a variety of dimension $d'$ changes
this factor by $p^{d'-i}$ by its primitive formula. Pushforwards
have the corresponding dimension twist. Thus the balanced
expressions commute with Frobenius after accounting for the Tate
twists. We need only this direction of the comparison.

\section{How an integral projective jet constrains Frobenius}
\label{sec:crys}
At a good unramified place $v$ of $K$ let $\sigma$ be the lift of
the $p$-power map on the residue field and $\varphi$ the endomorphism
of $\mathcal O_v[[t]]$ given by $\sigma$ on constants and $t_i\mapsto
t_i^p$. Let $\tau$ be the restriction to $K_0$ of the arithmetic
Frobenius at $v$. Use $\varphi^*$ to indicate application to the
entries of matrices, including the coefficients of cocharacters.

\begin{lem}\label{lem:fact}
There is an integral invertible matrix
$\beta_v(t)\in M(\mathcal O_v[[t]])$ such that the crystalline
Frobenius matrix in our frame satisfies
\begin{align}
 \Phi_v(t)
    &=P(t)\Phi_v(0)(\varphi^*P(t))^{-1}
      =\beta_v(t)(\varphi^*\mu_t)(p),\label{eq:fact}\\
 C_v&=\bar\beta_v(0)\,\overline{V_0(\tau\mu)}. \label{eq:conj}
\end{align}
The last equality uses the identification by the frame at $s$.
\end{lem}
\begin{proof}
First lift Frobenius on the $p$-adic completion of the smooth
\'etale chart over $\mathcal O_v$, using $t_i\mapsto t_i^p$ on the
coordinate space and the reduction Frobenius on the chart.
Formal \'etaleness gives uniqueness of the lift at each order.
Its restriction along the section agrees with the semilinear
marked section by the same uniqueness. Now complete at that
section. The integral crystalline comparison and
divisibility theorem in \cite[Theorem 3.2.1 and Remark 3.2.2]{LL}
apply after omitting finitely many places. Cohomology is locally
free and the Hodge sequence degenerates, as one can also see for
abelian schemes by spreading these properties from characteristic
zero. In degree one Frobenius is divisible by $p$ on the pullback of
$F^1$. For the two projectors $E_0,E_1$ of $\varphi^*\mu_t$ put
\[
       \beta_v=\Phi_v E_0+p^{-1}\Phi_v E_1 .
\]
This is integral. At the mark let $J_s$ represent the perfect
alternating form from a polarization, away from the primes of its
degree. Compatibility with Frobenius gives
\[
            \Phi_v(0)^t J_s \Phi_v(0)=p\,\sigma(J_s).
\]
Hence $\ord_v\det\Phi_v(0)=g$. Dividing the $g$ weight-one
columns by $p$ gives a unit determinant there, hence over the
entire power series ring. Horizontality gives the first equality
of \eqref{eq:fact} over $K_v[[t]]$ by uniqueness at the mark.

In the frame $b$ the semilinear operator acts by
$F_v(bx)=b\Phi_v(0)\sigma(x)$. Since $T_j$ has rational
coordinates, fixation of $bT_j$ gives $\Phi_v(0)T_j=T_j$.
Thus $\Phi_v(0)\in M(K_v)$. By \eqref{eq:fact} and $P\in G$,
both $\Phi_v(t)$ and $\beta_v(t)$ belong to $M$ over
$K_v[[t]]$. Use the schematic closure in $\GL(V)$ off a fixed
finite set of places. The equations hold over the integral ring
by injection into the field-coefficient ring. Reduction at zero,
where the Frobenius reduces to relative pullback, gives
\eqref{eq:conj}.
\end{proof}

For a cocharacter $\lambda$ in $M$ let $U_{\min}(\lambda)$ denote
the least-weight space of $\rho\circ\lambda$.
\begin{prop}[The line incidence]\label{prop:inc}
Assume the test $J=J_0$ of \eqref{eq:minortest} is used.
Whenever \eqref{eq:qgood} holds at a sufficiently large good place,
\begin{equation}\label{eq:inc}
       \bar u\ \in\
        \bar\rho(\bar\beta_v(0))\,\overline{U_{\min}(\tau\mu)}.
\end{equation}
\end{prop}
\begin{proof}
Fix a lattice from the chosen coordinates. All representation
maps, inverses on the groups and finitely many weight decompositions
are integral away from a fixed finite set. Pick a primitive lattice
vector $w$ with $\rho(\Phi_v(0))w$ a $K_v^*$-multiple of $u$,
by scaling the inverse image. Put $m_0$ equal to the least weight
of $\rho\circ(\tau\mu)$. This integer may be negative. Consider
\begin{equation}\label{eq:two}
 Z(t)=p^{-m_0}\rho(\Phi_v(t))\rho(\varphi^*P(t))w
     =p^{-m_0}\rho(P(t))\rho(\Phi_v(0))w.
\end{equation}
The first expression is integral through degree $Jp$. In fact the
normalized cocharacter factor is integral and reduces to the lowest
weight projector, and $P$ has integral coefficients through the fixed
degree $J$ off finitely many primes. Its reduction is
\[
 \bar Z(t)=\bar\rho(\bar\beta_v(t))\
    \overline{\varphi^*
          \big(e_{\tau,t}\rho^{\tau^{-1}}(P(t))\big)}\,\bar w
                                  \pmod{(t)^{Jp+1}}.
\]
The inverse Galois twist is essential because the representation
is applied \emph{after} pulling back the matrix. The minor in
\eqref{eq:minortest} remains a unit, so the expression is nonzero
to this precision. Before the invertible factor $\bar\rho(\bar\beta_v(t))$
the series lies in the image of a varying projector. The coefficients
at its first nonzero homogeneous degree therefore belong to the
image of the constant projector, by applying it again. After the
factor, those coefficients lie in the right side of \eqref{eq:inc}.

By the second expression in \eqref{eq:two}, $Z(t)$ equals its
normalizing component times $q(t)$, whose normalizing entry is
identically one. Both factors are integral through degree $Jp$ by
the first expression and \eqref{eq:qgood}. The first surviving
homogeneous term is thus a nonzero scalar polynomial times
$\bar q(0)=\bar u$. This proves the incidence without any
integrality assertion for the scalar used in choosing $w$.
\end{proof}

\subsection{Differentiating the projective identity}
We now prove the shorter test announced in
Proposition~\ref{prop:jet}. We shall need the incidence only
after passing to characteristic zero with prescribed intersection
dimensions. This lets us replace \eqref{eq:inc} by linear equations
expressing stability of a line.

\begin{prop}\label{prop:short}
Assume the Jacobian has generic rank $r$ and use
$J=1+s_r-s_{r-1}$. Put $z=\rho(\beta_v(0))^{-1}u$.
At every sufficiently large good $v$ satisfying \eqref{eq:qgood},
\begin{equation}\label{eq:rad}
  \big(\dd\bar\rho(\overline{\sigma E_j})\bar z\big)
                        \wedge\bar z=0 \qquad(1\le j\le r).
\end{equation}
In characteristic zero these equations for a nonzero vector say
exactly that it belongs to $U_{\min}(\tau\mu)$.
\end{prop}
\begin{proof}
Use $\rho$ both for the representation of $G_{\ad}$ and its
composite with $\pi$. Put $D=(\tau\lambda)(p)$ in the adjoint
group. From \eqref{eq:fact}, with $h$ as in \eqref{eq:bigcell},
we obtain the exact identity of projective germs
\begin{equation}\label{eq:pridentity}
 [\rho(\beta_v(t)\,\varphi^*m(t))^{-1} q(t)]
    =[\rho(D\,\varphi^*(h(t)^{-1})D^{-1})z].
\end{equation}
Indeed, writing $D_M=(\tau\mu)(p)$, the underlying matrix identity is
\[
 (\varphi^*m)^{-1}\beta_v^{-1}P
   =D_M\,\varphi^*(m^{-1}P)\,D_M^{-1}\beta_v(0)^{-1}.
\]
The transformation on the left of \eqref{eq:pridentity} and its
inverse are integral. The right side factors with
$\rho(D\,\varphi^*(a^{-1})D^{-1})$ on the left. We can remove
this factor and its inverse through degree $Jp$ integrally.
Indeed in the weight decomposition for $\tau\lambda$ the
parabolic preserves the filtration by weights at least $i$.
Conjugating a block from weight $j$ to weight $i\ge j$ multiplies
it by $p^{i-j}$. The coefficients needed before conjugation come
only from the fixed jet of $a^{\pm1}$ through degree $J$, integral
at all remaining places.

Write $w=(t_1^p,\ldots,t_d^p)$, and let $\sigma X(w)$ denote
the series obtained by applying $\sigma$ to coefficients, including
the basis vectors. The projective germ remaining is represented by
\[
             \exp\big(-\dd\rho(\sigma X(w))/p\big)z .
\]
The differential is applied \emph{after} the twist. The vector $z$
is primitive because $u$ is normalized and $\rho(\beta_v(0))$ is
integrally invertible. Normalize by a component which is a unit at
zero. The resulting vector $Q(w)$ has coefficients in $K_v[[w]]$,
integral through degree $J$ by the preceding transformations and
\eqref{eq:qgood}. Its constant term is a unit multiple of $z$.

Differentiate in the independent variables $w_i$ before reducing.
Commutativity of $\fg_{-1}$ allows the exponential to be
differentiated termwise as a commuting exponential. Wedging with
$Q$ eliminates the derivative of the normalizing scalar. With
$F_j=(\dd\rho(\sigma E_j)Q)\wedge Q$ this gives
\begin{equation}\label{eq:adj}
       \sum_j \sigma(A_{ij})(w) F_j(w)
                           =-p\,(\partial_{w_i}Q)\wedge Q .
\end{equation}
Every coefficient on the right through degree $J-1$ belongs to
$p\mathcal O_v$ in the exterior-square lattice.

Use the rows of the chosen minor $\Delta$ of order $s_r$ and
multiply by the adjugate of this twisted square matrix. The
cofactors have order at least $s_{r-1}$. Thus the part of degree
$s_r$ of the new right side uses only coefficients through
$s_r-s_{r-1}=J-1$ of the old right side. The needed cofactor
coefficients are integral by the fixed jets retained above.
On the left this part is $[\sigma\Delta]_{s_r} F_j(0)$.
Since some coefficient of the initial form is a unit,
$F_j(0)$ vanishes modulo $p$. This proves \eqref{eq:rad} without
reducing any uncontrolled higher coefficients.

In characteristic zero the negative weight algebra consists of
nilpotent operators. If it preserves a line it kills the line.
Each weight component of a generator is then killed separately.
A nonzero such component of weight $m$ generates the irreducible
module by the enveloping algebra. Order a Poincar\'e--Birkhoff--Witt
basis with positive factors first, weight-zero factors next and
negative factors last. The generated module has no weights below
$m$. Hence $m$ is the least weight. The converse is immediate.
\end{proof}
\section{A parabolic obstruction and the density conclusion}
\label{sec:par}
Choose a geometric simple factor $G_i$ of $G_{\ad}$ acting
nontrivially on $U$. Call $\tau\in\Gal(K_0/\bQ)$ active if the
projection of $\pi(\tau\mu)$ to $G_i$ is nonzero.
By Section~\ref{sec:tensors} some $\tau_0$ is active.

\subsection{Incidences and a fixed flag}
We use the following elementary specialization principle. For
a fixed $\tau$, the existence of $\beta\in M$ with
\begin{equation}\label{eq:incchar0}
      u\in\rho(\beta)U_{\min}(\tau\mu)
\end{equation}
is an algebraic incidence over the number field. It can be combined
with any prescribed list of intersection dimensions of
$\beta V_0(\tau\mu)$ with finitely many fixed subspaces. Write rank
conditions by minors, adjoining inverses to nonzero minors and
taking finitely many alternatives. If a pattern is impossible in
characteristic zero, the Nullstellensatz and clearing denominators
make it impossible in all but finitely many residue characteristics.
Thus each occurring pattern outside a finite set can be realized
in characteristic zero. We do not lift any particular residue
matrix.
We use witnesses over $\overline{\bQ}$. We may omit the line
condition altogether or replace it by \eqref{eq:rad} with
$z=\rho(\beta)^{-1}u$. The replacement is equivalent in
characteristic zero by Proposition~\ref{prop:short}.

Suppose first that some active type $\tau_0$ admits
\eqref{eq:incchar0}. Put
$\lambda=\beta(\tau_0\mu)\beta^{-1}$ for one solution. As an
irreducible representation of a product, $U$ is a tensor product.
The minimum of the total weight is the sum of the separate minima.
In particular $u$ has the minimum weight for $\lambda_i$, the
projection to $G_i$, and this is strictly negative. Indeed the
representation is nontrivial on the simple factor, the nonzero
cocharacter acts nontrivially there, and its trace of weights is
zero since the determinant is a character of a semisimple group.

\begin{lem}[A fixed parabolic]\label{lem:instab}
There is a nonzero cocharacter $a$ of $G_i$ such that
$\Stab_{G_i}([u])\subset P_a$, where $P_a$ denotes the parabolic
of roots nonnegative on $a$.
\end{lem}
\begin{proof}
This is the instability argument of Kempf \cite{Kempf}.
We recall the optimal cocharacter argument in this case. For a
nonzero cocharacter $b'$ put $m(u,b')$ equal to the minimum weight
occurring in $u$. The opposite of $\lambda_i$ has positive minimum.
Maximize $m(u,b')/\|b'\|$ using a rational Weyl-invariant positive
definite form on the cocharacter space, extended by conjugacy.
A positive maximum is attained on an integral ray. Indeed after
conjugating into a fixed torus there are only finitely many weight
supports. For each support admitting positive minimum, the optimal
ray is the ray corresponding to the closest point to zero in the
convex hull of the weights. Orthogonal projection and Cauchy--Schwarz
prove this assertion and uniqueness of the ray. This point is
rational by projection to the affine span of its minimal face.

A maximizing cocharacter can be conjugated within its parabolic
without changing the minimum, since the parabolic preserves the
filtration by weights at least $j$ for every $j$. Two resulting
parabolics share a maximal torus, by Bruhat decomposition. Conjugate
each cocharacter within its own parabolic into that torus.
Uniqueness of the ray there makes the parabolics equal. The line
stabilizer therefore normalizes a unique proper parabolic, and is
contained in it by self-normalization.
\end{proof}

Enlarge this proper parabolic to a maximal one. If no active
type admits the incidence, choose any maximal parabolic in $G_i$.
In either case use the primitive generator $a$ of the corresponding
chamber ray in the lattice of the covering almost simple factor
$\widetilde G_i\subset G$. Thus $P_a$ in $G_i$ now denotes the
selected maximal parabolic. Make one finite Galois extension of $K$
to define these choices and split all groups. Put $\Gamma=\Gal(K/\bQ)$.
For $\tau\in\Gamma$ write $\nu_\tau$ for the projection of
$\pi(\tau\mu)$ to $G_i$, up to conjugacy, and let $\tau_v$ denote
arithmetic Frobenius. For the extreme weights
$l,h$ on $V$, put $W_j=V_{\ge j}(a)$ for $l<j\le h$.
Let $C_v$ be the Frobenius plane, and put
\[
 S_v=\sum_{l<j\le h}\left(\dim(W_{j,v}\cap C_v)-\frac{\dim W_j}{2}\right).
\]
Identify rational cocharacter spaces through central isogenies.
The trace form $b$ on the selected simple Lie algebra is induced by $V$.
On a split torus it is a positive definite Weyl-invariant form on real
cocharacters. With $a,\nu_\tau$ represented in one torus and $\mathcal W_i$
the Weyl group, define
\[
 H_\tau=\max_{w\in\mathcal W_i}-b(a,w\nu_\tau),
 \qquad L_\tau=\max_{w\in\mathcal W_i} b(a,w\nu_\tau).
\]
Both are positive on active types, since each nonzero Weyl orbit spans the
irreducible root space and has barycenter zero. They vanish on inactive
types. The definitions use only conjugacy classes.

\begin{lem}\label{lem:sign}
For all sufficiently large good places $v\mid p$,
\begin{equation}\label{eq:point}
 S_v\ \ge\ H_{\tau_v}-(H_{\tau_v}+L_{\tau_v})\,
                   \mathbf{1}_{\mathcal E_*}(p).
\end{equation}
\end{lem}
\begin{proof}
Use \eqref{eq:conj} and the finite-pattern argument with all $W_j$.
Over $\overline{\bQ}$ choose $\beta$ realizing the same intersection
dimensions with $C=V_0(\lambda')$, initially writing
$\lambda'=\beta(\tau_v\mu)\beta^{-1}$. For $p\notin\mathcal E_*$
include \eqref{eq:incchar0} by Proposition~\ref{prop:inc} or
Proposition~\ref{prop:short}. For other primes use just the plane.
Write $\lambda'_i$ for the projection to $G_i$.

Take a common maximal torus of $P_a$ and $P_{-\lambda'_i}$.
Conjugate the two cocharacters independently into this torus on
the selected factor, using elements of their respective parabolics,
lifted through $\widetilde G_i\to G_i$. Denote the first result by
$a'$ and continue to write $\lambda'$ for the second. The first
operation preserves every $W_j$. The second preserves $C$ because
the preimage of $P_{-\lambda'_i}$ in $\widetilde G_i$ lies in
$P_{-\lambda'}$ in $M$, and the only weights on $V$ are $0,1$.
The other simple and central parts commute with this factor. Thus
the resulting cocharacters commute. For $A'=\dd a'(1)$,
\[
 S_v=\tr_C A'=-\tr_V(A'\dd\lambda'(1))
       =-b(a,w\nu_{\tau_v})\quad\text{for some }w\in\mathcal W_i.
\]
The trace pairing with all other simple ideals and the center is zero.
This proves $S_v\ge -L_{\tau_v}$ at every good place.
Indeed a weight $b'$ is counted $b'-l$ times, $\dim C=\dim V/2$
and $\tr_V A'=0$. Also $\dd\lambda'(1)$ projects onto weight one.
Orthogonality of different ideals follows from invariance of the
trace form and perfectness.

For $p\notin\mathcal E_*$ and an active type, before conjugation
the negative root spaces for $\lambda'_i$ annihilate $u$ by
minimality of the weight. They lie in $\Lie P_a$ by
Lemma~\ref{lem:instab}. Their sum is the Lie algebra of the
unipotent radical of $P_{-\lambda'_i}$, preserved by the second
conjugation. Thus $\alpha(-\lambda'_i)>0$ implies
$\alpha(a')\ge0$. Ordering roots first by $-\lambda'_i$ and then
by $a'$, breaking remaining ties generically, puts the pair in a
common closed chamber. Its pairing is maximal on the orbit. Reflecting
a vector across a simple wall on whose negative side it lies weakly
increases its pairing with a dominant vector. Iterating into the dominant
chamber proves maximality. The argument includes the inactive case,
where both extrema vanish. Hence $S_v=H_{\tau_v}$ off
$\mathcal E_*$, proving \eqref{eq:point}.
\end{proof}

\subsection{The frequency of first denominators}
\begin{proof}[Proof of Theorem~\ref{thm:relative} and Proposition~\ref{prop:jet}]
Complex conjugation $c\in\Gamma$ sends the class of $\mu$ to the class
of the complementary cocharacter. Indeed a genuine Hodge splitting
has conjugate weights on $H^{1,0}$ and $H^{0,1}$ interchanged, and
their sum is scalar. Passing through $\pi$ kills the scalar, so
$H_{\tau c}=L_\tau$. A probability average over $\Gamma$ gives
\[
 \mathbb E H=\mathbb E L=\tfrac12\mathbb E(H+L).
\]

\noindent Let $\Gamma_a$ stabilize the geometric node consisting of the
factor and the conjugacy class of its maximal parabolic. A Galois element
in $\Gamma_a$ sends $a$ to a conjugate primitive ray generator, since the
lattice comes from the algebraic group. It preserves the rational trace
form. Thus $H$ and $L$ are constant on every set $\Gamma_a\tau$.
There are $q=[\Gamma:\Gamma_a]\le n$ such sets. In particular
\[
 M_*=\max_\tau (H_\tau+L_\tau)>0,\qquad
       \frac{\mathbb E H}{M_*}\ge\frac{1}{2q}.
\]

Let $\langle f\rangle_p=\sum_{v\mid p}[K_v:\bQ_p]f(\tau_v)/[K:\bQ]$.
This is the class average of $f$ at $p$, even if $f$ itself is not a
class function. The same notation with $S$ means the weighted average
of $S_v$. Theorem~\ref{thm:rank} applied to the fixed $W_j$ gives
$\sum_{X/D<p\le X}(\log p)\langle S\rangle_p/p\le O(1)$ uniformly for
$1\le D\le X^{1/3}$. Combining with \eqref{eq:point} yields
\begin{align*}
 M_*\sum_{\substack{X/D<p\le X\\p\in\mathcal E_*}}\pp
 &\ge \sum_{X/D<p\le X}\pp\langle H\rangle_p-O(1)\\
 &=(\mathbb E H)\log D+o(1+\log D)-O(1).
\end{align*}
For the last step write the log-weighted prime counting function as
$(\mathbb E H)z+o(z)$ by Chebotarev. Partial summation costs at most
$(2+\log D)$ times the supremum of the relative error for
$z\ge X^{2/3}$. The other bounded error may depend on the chosen
subspaces and the specialized variety.

For $D>X^{1/3}$, partition using upper endpoints $X,X^{2/3},\ldots$,
stopping at $X/D$ or a bounded endpoint. The accumulated rank error
is $O(1+\log\log X)=o(\log D)$. The two endpoint Chebotarev errors
are $o(\log X)$ in total by partial summation, which suffices
since $\log D>(\log X)/3$. This proves \eqref{eq:frequency}.
If the selected node is fixed then $H$ and $L$ are constant and
equal. The ordinary prime harmonic estimate gives \eqref{eq:half}
directly from \eqref{eq:point}. All these estimates hold for the
smaller set $\mathcal E_*$.
Choose $D=D_0$ fixed and large enough to make the limiting right
side positive. In this interval each summand is at most
$D_0\log X/X$, so the count is $\gg X/\log X$ for all sufficiently
large $X$. This is positive lower prime density.
Finally the algebraic frame with $P\in G$ gives the reverse
transcendence-degree bound $\le\dim G$ over the original algebraic
base as well. Indeed a polynomial relation over $\bC(t)$ between
a fixed finite set of monomials in the original matrix entries
descends to $\overline k(t)$ by taking the coefficient matrix after
clearing denominators and bounding polynomial degrees. Its columns
have entries in $\overline k$, so dependence is unchanged by
extension of constants. This proves the asserted equality.
\end{proof}

\subsection{Algebraic observations and formal leaves}
\begin{proof}[Proof of Corollary~\ref{cor:main}]
The field $\mathcal B(P)$ is differential. An algebraic tuple over
it and all its derivatives remain algebraic over it by separability.
Thus $\trdeg_{\mathcal B}L(P)\le\dim G$, while a transcendental
coordinate gives $\trdeg_{\mathcal B}L\ge1$. This gives the strict
dimension drop in Theorem~\ref{thm:relative}.

For the geometric formulation work near the section in \'etale
coordinates whose first $d$ coordinates restrict to parameters on
the foliation. One may first localize the coefficient domain to
make this choice. Normalize the leaf as a graph over these parameters.
Take the dual fields $D_i$ satisfying
$D_i t_j=\delta_{ij}$. Their brackets vanish by involutivity and
the parameter test. Taylor evaluation intertwines $D_i$ and the
partials. Its prime kernel cuts out the local Zariski closure $Z$.
If all graph coordinates are algebraic, $\dim Z=d$. The kernel
is $D_i$-stable. The singular ideal $\mathrm{Fitt}_d(\Omega^1_{Z/\bC})$
is stable as well, by functoriality under the dual-number
automorphism $1+\varepsilon D_i$ over $\bC[\varepsilon]/(\varepsilon^2)$.
If the mark were singular all iterates of any element of this ideal
would vanish there. Its Taylor image would be zero, forcing the
ideal to be zero in the coordinate ring of $Z$, contrary to generic
smoothness. Thus $Z$ is smooth near the mark and its tangent
coincides with the foliation there. Conversely an algebraic leaf gives
algebraic graph coordinates by the local parameter map and dimension.
The completion of \cite[Definition 2.2.5]{LL} gives integral
prefixes through $g(p)$ over the localized ring. Indeed its generators
involving a $p$ denominator have order at least $g(p)+1$, and each
power of the ideal of completion has at least the corresponding
total order. The assertion therefore passes to the completion.
Changes to the graph parameters use inversion of a fixed invertible
linear term and preserve such prefixes. If $g(p)/p\to\infty$ the
theorem rules out a transcendental coordinate. Products of
abelian schemes give block sums in degree one.
\end{proof}

\subsection{The original coefficient ring}
Here are the model details for the corollary. Work first on any
base open on which the smooth chart and the indicated parameters
exist around the section. Denote its finite-type ring by $R$.
The dual frame $D_i$ of the foliation has $D_i t_j=\delta_{ij}$.
Its brackets lie in the foliation and kill the parameters, hence
vanish. The normalized map is given on an affine function $f$ by
\[
        f\longmapsto\sum_\alpha(D^\alpha f)(s)t^\alpha/\alpha! .
\]
Thus every coefficient lies in $R\otimes\bQ$. The chart can
include any inverses needed around the section. Algebraicity over
$\bC(t)$ descends to $\Frac(R)(t)$ by coefficient rank. For each
algebraic graph coordinate apply the homogeneous recursion of
Lemma~\ref{lem:loss} with no $Y$, choosing the polynomial over the
fraction field. It gives coefficients in $R[1/b]$ for a fixed
nonzero $b\in R$.

To remove this localization, for almost all $p$ we have
\[
 (R\otimes\bQ)\cap (R[1/b]\otimes\bZ_{(p)})
                      =R\otimes\bZ_{(p)}
 \quad\text{inside }\Frac R .
\]
Indeed the integer-torsion ideal of $R/bR$ is finitely generated
and killed by one integer. Outside its prime divisors the relation
$ba=pc$ forces $c\in bR$, hence $a\in pR$. Thus $b$ acts injectively
modulo $p$, and by induction modulo every $p^n$. Clearing denominators
gives the equality. Consequently each coordinate lies in
$R[1/N][[t]]$ for one integer $N$, since an integer denominator
prime to $N$ can be cancelled one prime power at a time.

Write $I=(t)$. In the notation of \cite[Definition 2.2.5]{LL}
let $C$ be the ring generated by $R[[t]]$ and the submodules
$I^{g(p)+1}R[1/p][[t]]$ for all primes $p$. Let $J$ be the sum
of $IR[[t]]$ and these submodules. Truncation through $g(p)$ over $R_{(p)}$
kills $J^{g(p)+1}$, so extends to the completion. It survives local
parameter inversion with an invertible linear part. Conversely put
$A=R+IR[1/N][[t]]$, $A_+=IR[1/N][[t]]$. Set $g(p)=0$ at $p\mid N$,
and for instance $g(p)=p^2$ elsewhere. Single-prime partial fractions
give $A\subset C$ and $A_+\subset J$. Moreover
$A_+^a=I^aR[1/N][[t]]$. Thus the integral maps with constant mark
glue on the truncations of $A$ and compose with $\operatorname{Spf}\widehat C\to
\operatorname{Spf} A$. This argument never identifies arbitrary fixed prefixes
with membership in the completion.

These arguments are local on a finite base cover. For a global
presentation put $P_s=s^*\mathcal F$ and use the formal bundle
associated to $P_s$ as source. A normalization can be chosen
globally. Split the surjection
$s^*\Omega^1\to P_s^\vee$ and lift the chosen copy of $P_s^\vee$
to functions in the ideal of the section modulo its successive
powers. The lifts exist by projectivity on the affine base and
the surjections between the infinitesimal neighborhoods. These
neighborhoods are finite over the base, so the module
maps glue. Reparametrize the local integral maps by these lifted
functions. Their linear terms are invertible and the transitions
are now just linear changes of basis. Uniqueness over the fraction
field and coefficientwise injection give gluing after inverting a
single integer. If $(P_s)_{\bQ}$ is free, choose a basis there and
clear integer denominators. It is a basis after inverting a fixed
integer, by finite generation of kernel and cokernel. This yields
the free-disk presentation in \cite[\S2.2]{LL}. Without freeness
the disk notation is understood locally, or with the indicated
formal bundle. A free disk with invertible tangent map would itself
trivialize $(P_s)_{\bQ}$. Integrality is a property of the existence
of a presentation. A general characteristic-zero reparametrization
need not preserve the arithmetic of its own coefficients.

\begin{rem}[Why a tangent hypothesis occurs]
Embed the ring $R=\bZ[1/2,u,v]/(v^2-u^3+u)$ in $\bC$ using a transcendental $u$
and a root $v$. The ideal $I=(u,v)$ is invertible. Near its zero
locus $u^2-1$ is a unit and $u=v^2/(u^2-1)$, so $v$ generates it.
Elsewhere it is the unit ideal. Over $\bQ$ one has $I^2=(u)$ since
$I^2=u(u,v,u^2-1)$. If $I=(h)$, the involution $v\mapsto-v$ preserves
$I$ and yields $(h\bar h)=(u)$. Contraction to $\bQ[u]$, over which
the coordinate ring is free with basis $1,v$, gives
\[
 h\bar h=A(u)^2-(u^3-u)B(u)^2=c u,\qquad c\in\bQ^\times .
\]
The two leading degrees have opposite parity when both terms occur.
Their maximum cannot be one. This contradiction proves nonfreeness.

Take $X=\operatorname{Spec}_R\operatorname{Sym}(I^\vee)$ with its zero section and the full
relative tangent foliation. Its complex leaf is algebraic, its
normalized local graph is trivial and the marked tangent is $I$.
There is no free marked disk over $R_{\bQ}$. Thus the literal global
object can fail to exist even for a constant period system. This is a
formulation issue independent of the arithmetic bounds.
\end{rem}
\subsection{An exact elliptic test}
Assume $G=\SL_2$ in degree one of an elliptic scheme. In the flat
frame write $e\ge1$ for the order of the displacement of the Hodge
line from its initial value in a regular affine coordinate. This is
finite by monodromy. The group $M$ is $\GL_2$ because it contains the
scalars and $G$.

\begin{prop}[Elliptic improvement]\label{prop:ell}
For every strict drop the bound $B=e+1$ suffices. More precisely, for
some constant $c_Y$ the primes with $\nu_p\le ep+c_Y$ have weight at least
$\tfrac12\log D-O(1)$ on each interval of Theorem~\ref{thm:rank}.
\end{prop}
\begin{proof}
A proper algebraic subgroup of $\SL_2$ has solvable identity component,
whose Lie algebra has dimension at most two. By triangularization
some line of the standard representation has finite orbit under the
whole subgroup. Its transported projective coordinates are algebraic
over the relative differential field by Lemma~\ref{lem:sub}. Use the standard representation of $M$ in the injectivity test of Section~\ref{sec:crys}. It is rational and needs no twist.
The kernel of the least quotient in the flat frame is precisely the
moving Hodge line. A nonzero vector off the initial line survives in
degree zero. A vector on it first survives in degree $e$. Hence $J=e$.

After the single specialization, Lemma~\ref{lem:loss} and the proof of
Proposition~\ref{prop:inc} show that $\nu_p>ep+c_Y$ forces the fixed specialized
line into $C_v$ at \emph{every} $v\mid p$ for large $p$.
Theorem~\ref{thm:rank} for this line bounds the total weight of those primes by
$\tfrac12\log D+O(1)$. Subtraction proves the claim.
\end{proof}

\subsubsection*{Sharpness}
Take the Legendre family $v^2=z(z-1)(z-x)$ at $x=1/2$ and pull back
by $x=1/2+t^e$. Its scalar Picard--Fuchs equation is
\[
  x(1-x)y''+(1-2x)y'-\tfrac14 y=0.
\]
For $\omega=\dd z/v$ the same differential operator applied to $\omega$
gives $\dd_z(z(z-1)/(2(z-x)v))$ by differentiation. The classes
$\omega,\partial_x\omega$ form a basis. Otherwise a differential of the
second kind with one double pole at $z=x$ would have a primitive with
one simple pole on an elliptic curve. The flat coordinates of $\omega$
therefore give a fundamental pair, with nonzero Wronskian. The initial
period displacement has order one in $x-1/2$ and order $e$ after pullback.
The scalar solutions here are entries or constant linear combinations
of entries of the inverse horizontal matrix in that algebraic basis.
For $e>1$ we pull back the frame $(\omega,\partial_x\omega)$
itself, so it is still regular and invertible at the mark.
\noindent For clarity, the local exponents at $0$ and $1$ are $0,0$,
and those at infinity are $1/2,1/2$. The three monodromies have
product one. The first two are unipotent with distinct fixed lines,
since a shared line would force their product to have eigenvalue one.
Neither can be the identity. Their Zariski closures contain the two
root subgroups in the basis of the two fixed lines, hence generate
$\SL_2$. Removing branch values and using finite index shows that
the ramified base change retains this connected group.

Write $A(u)$ for the even solution about $u=x-1/2=0$ with $A(0)=1$.
\[
 (n+2)(n+1)A_{n+2}=(2n+1)^2 A_n,\qquad
 A_{2m}=\frac{\prod_{j=0}^{m-1}(4j+1)^2}{(2m)!},\quad A_{2m+1}=0.
\]
For an odd prime $p\equiv1\bmod4$ every $q=p^a$ has least solution
$j=(q-1)/4$ to $q\mid4j+1$. Writing $m=bq+c$ with $0\le c<q$, the
contribution from this power to the numerator valuation is
$2b+2\mathbf{1}_{c>(q-1)/4}$, at least $\fl{2m/q}$. Summing over all
$a\ge1$ proves integrality in every degree. For $p\equiv3\bmod4$ the
first numerator factor divisible by $p$ occurs at $j=(3p-1)/4$.
At $m=(p+1)/2$ it has yet to occur, whereas $(2m)!$ has valuation
one. All earlier coefficients are integral. Over $R=\bZ$ we obtain
\[
 \nu_p(A(t^e))=
 \begin{cases}
 e(p+1),&p\equiv3\bmod4,\\
 \infty,&p\equiv1\bmod4 .
 \end{cases}
\]
The infinitely many failures prove transcendence by the algebraic
power series denominator bound, hence the strict drop by the tower
formula. The prime number theorem in the two classes gives exactly
$1/2$ in Theorem~\ref{thm:relative} and in ordinary prime density for
$B\ge e+1$. No integer $B\le e$ works here.
Multiplying by $t^m$ exhibits an arbitrarily large fixed delay for
the same family. Thus a bound of the form $ep+c$ with a single
$c$ for every observation is impossible.
\section{Transfer through the adjoint variation}\label{sec:transfer}

An abelian variety at a single Hodge-generic complex point can suffice
for the application of Theorem~\ref{thm:relative}. We give the
construction, including the finite cover and the change of constants.
A rational Hodge structure is \emph{of abelian type} here if it
belongs to the tensor category generated by the first cohomology of
complex abelian varieties, allowing duals and direct summands. This
includes Tate twists by use of a polarization.

For the passage to weight one compare \cite[\S8]{Commelin} and
\cite[Theorems 6.2--6.3]{Chen}. We need a lift of a variation
and a comparison of its differential fields. In this section $M$
denotes connected monodromy, replacing the earlier notation $G$.
\begin{thm}[Adjoint transfer]\label{thm:transfer}
Use $S,s,t,k,Y,R,\mathcal B,L$ of Section~\ref{sec:intro}. Let
$P_V$ be the normalized horizontal matrix of a regular-singular
algebraic flat bundle over $S/k$ in an algebraic frame over $k$
regular at $s$. Suppose
its complex local system is the complexification of a pure polarizable
integral variation $V$. Let $M$ be its connected algebraic
monodromy group over $\bQ$ in the Betti representation. In the
fiber at a Hodge-generic complex point $b$, take
\[
             \mathfrak m=\Lie M\subset\operatorname{End}(V_{b,\bQ}).
\]
This is a Hodge substructure. If it is of abelian type, then
Theorem~\ref{thm:relative} and Corollary~\ref{cor:main} hold with
$P_V,M$ in place of $P,G$. In particular it suffices that $V_{b,\bQ}$
be of abelian type. The point $s$ is unrestricted.
\end{thm}

\begin{proof}
The case $M=1$ has algebraic horizontal matrix by regular-singular
Riemann--Hilbert after a finite cover. Assume $M\ne1$. Pass to a
connected finite \'etale cover over $\bC$ so the monodromy lies in
$M$. Trivialize $V$ on the universal cover, and take the generic
Mumford--Tate group $Q=\operatorname{MT}(V_{b,\bQ})$. All Hodge
homomorphisms $h_x$ on the universal cover take values in
$Q_{\mathbf R}$ by genericity \cite[6.14]{MilneModuli}.
By Andr\'e's normality theorem \cite[\S5, Theorem 1]{A92},
$M$ is normal in $Q^{\rm der}$. Hence it is semisimple and normal
in $Q$. The action of $Q$ on $\mathfrak m$ has image $M^{\ad}$
by the decomposition into almost simple factors. It follows that
$\mathfrak m$ is a subvariation of $\operatorname{End}V$ with
generic Mumford--Tate group exactly $M^{\ad}$. Indeed the induced
Hodge homomorphism at $b$ generates the image of $Q$ over $\bQ$.

\smallskip
\noindent\emph{Lifting the monodromy.}
Let $H=H^1(B,\bQ)$ for a product of complex abelian varieties
witnessing the hypothesis on $\mathfrak m$, and put
$T=\operatorname{MT}(H)$. Action on the Hodge summand
$\mathfrak m$ in a tensor construction gives a surjection
$T\to M^{\ad}$ matching Hodge homomorphisms at $b$. Its image is
the indicated group by minimality of both Mumford--Tate groups.
Consequently
\[
 T^{\ad}\simeq M^{\ad}\times N
\]
over $\bQ$, and the connected inverse image $J$ of the first factor
in $T^{\rm der}$ is centrally isogenous to $M^{\ad}$.

The adjoint monodromy $\Gamma\subset M^{\ad}(\bQ)$ lifts to
$J(\bQ)$ after passage to finite index. To see this, write $Z$ for
the finite central kernel. The obstruction homomorphism into
$H^1(\bQ,Z)$ has finite image, since $\Gamma$ is finitely generated
and the target is abelian of bounded exponent. Replace $\Gamma$ by
the kernel of this homomorphism. Its full rational inverse image
in $J$ preserves a lattice in $H$. Indeed $\Gamma$ preserves the
lattice $\mathfrak m\cap\operatorname{End}(V_{b,\bZ})$, with
torsion discarded. Each entry of the representation on $H$ is
integral over $\bQ[M^{\ad}]$ by finiteness. The coefficients of
its monic equation have bounded denominators on $\Gamma$, since
they are polynomials with fixed rational coefficients in the adjoint
matrix entries and inverse determinant. The rational root theorem
bounds the denominators of the lifted entries uniformly. The sum of
translates of any fixed lattice is therefore a lattice. In this
lattice the congruence kernel modulo $3$ meets $Z$ trivially, since
it is torsion free. Its image has finite index in $\Gamma$ and
admits the desired lift. The corresponding finite topological cover
is algebraic and \'etale by Riemann existence. Denote the resulting
smooth connected base by $S'$.

\smallskip
\noindent\emph{Lifting the Hodge filtration.}
The connected real conjugacy orbit of the Hodge homomorphism for $H$
identifies via the adjoint quotient with the product of the
corresponding orbits for $M^{\ad}$ and $N$. Indeed the central
component is fixed under conjugation, and central isogenies are onto
on real identity components. This is an identification of complex
period domains. On compact duals the stabilizer of a Hodge filtration
is the parabolic defined by the Hodge cocharacter. It contains the
center and in the adjoint group is the product of the two
parabolics. The real orbits are open in these flag varieties, by
opposition of the Hodge and conjugate filtrations.

The period map of $\mathfrak m$ takes values in the indicated first
orbit. For clarity, along a smooth path the homomorphisms $h_a$ into
$M^{\ad}(\mathbf R)$ have trivial weight and vary by real connected
conjugation. On the compact circle the logarithmic derivative
$X_a(u)=(\partial_a h_a(u))h_a(u)^{-1}$ satisfies the cocycle
identity. Averaging in the second argument gives
$X_a(u)=Z_a-\operatorname{Ad}(h_a(u))Z_a$ with $Z_a=\int X_a$.
Integrating $g'_a=Z_a g_a$ proves the assertion. The filtration
on $\mathfrak m$ is holomorphic, being the intersection with the
filtration on $\operatorname{End}V$ in constant ranks. Its map to
the first flag variety is holomorphic since the adjoint representation
is faithful and realizes that variety as a closed orbit in the
filtration space.

Hold the second orbit coordinate fixed at its value for $B$.
The resulting holomorphic map to the weight-one domain is equivariant
for the lifted monodromy, which acts trivially on that second factor.
It defines a polarized integral variation of weight one on $S'$.
Transversality is automatic, and the polarization on $H$ is preserved
by $J$ and may be scaled to be integral on the invariant lattice.
Riemann's theorem in families \cite[Theorem 7.11]{MilneModuli}
applied to the dual homology variation realizes it by an abelian
scheme $\mathcal A/S'$. The polarization corresponds by full
faithfulness to a homomorphism to the dual abelian scheme, after
clearing denominators. It is a polarization fiberwise by the
Riemann relations. Taking cohomology gives our weight-one variation.
Its generic Mumford--Tate group is $T$, since all the lifted
homomorphisms take values in $T$ and at the chosen lift of $b$
we recover the original homomorphism generating $T$.
Connected monodromy is $J$, by density of its projection and
finiteness of the kernel. The differentials of the central maps
$M\to M^{\ad}$ and $J\to M^{\ad}$ identify the common adjoint
local system $\mathfrak m$ inside both endomorphism variations.
The projected flag of the lifted variation is precisely the
original adjoint flag, since the second orbit coordinate is fixed.

\smallskip
\noindent\emph{Comparison of period fields.}
Use the pulled-back parameters at a lift of $s$. By regular-singular
Riemann--Hilbert the two inclusions of local systems are algebraic
horizontal maps of connections, using regularity of Gauss--Manin
\cite[II, Theorems 5.9 and 7.9]{Deligne}.
Consequently the normalized period field of $\mathfrak m$ over
algebraic germs is contained in each of the two period fields.
Indeed fundamental matrices in endomorphism bundles are given by
conjugation, and an inclusion in algebraic frames admits a left
inverse over the function field. All three period fields have
transcendence degree $\dim M$ by regular-singular monodromy density.

Here is a direct dimension check. For connected monodromy closure
$D$, choose by Chevalley's theorem a line with stabilizer $D$ in
a rational representation of the ambient general linear group.
The associated flat line subbundle is algebraic by regular-singular
Riemann--Hilbert. The fundamental matrix must carry its initial
line to that algebraic line, giving an upper bound $\dim D$ by the
dimension of the transporter. Conversely, polynomial relations over
the function field persist under analytic continuation. All right
translates of the matrix by monodromy satisfy them, hence so do all
translates by $D$. This gives the lower bound after extending to a
field of meromorphic germs. Algebraic extension of the function field
does not change transcendence degree.

The cover, the lifted point, the abelian scheme with polarization,
the algebraic connections, maps and frames are defined over a
finitely generated extension $k'/k$ inside $\bC$. Enlarge it as
needed for this finite list. The dimension check descends to $k'$.
Indeed the rank of any finite family of power series over $k'$ is
unchanged by extension of constants, as witnessed by minors of their
coefficient matrix. Apply this to finite lists of monomials in $t$
and the matrix entries after clearing rational-function denominators.
With $\mathcal B'$ defined using $k'$, both period fields are
therefore algebraic over $\mathcal B'(P_{\mathfrak m})$. Writing
$P_A$ for the abelian matrix and $L'=\mathcal B'\langle Y\rangle$,
we have
\[
 \trdeg_{L'}L'(P_A)
 = \trdeg_{L'}L'(P_V)
 \le \trdeg_L L(P_V).
\]
Theorem~\ref{thm:relative} applies on $S'$, since
$\dim J=\dim M$. The central isogenies give equal absolute ranks
and identify the actions on the absolute Dynkin diagrams. All
auxiliary choices were made independently of
$Y$, and a failure of integrality after enlargement implies failure
in the original ring. For the corollary a transcendental coordinate
algebraic over $\mathcal B(P_V)$ forces a strict drop by the tower
formula.
\end{proof}

For the family version of Kuga--Satake see also
\cite[\S4.6]{Moonen}. We use the construction at just one point.

\begin{cor}[K3 type]\label{cor:k3}
The conclusions hold for every polarizable integral variation
of K3 type with
a regular-singular algebraic realization as above, including the
primitive degree-two cohomology of a smooth polarized K3 family.
They allow arbitrary prescribed horizontal vectors, projective
coordinates on regular charts and algebraic observations of all
matrix entries together.
\end{cor}
\begin{proof}
After a Tate twist the Hodge numbers in bidegrees $(1,-1),(0,0)$
and $(-1,1)$ are $1,n,1$. At a Hodge-generic point, the classical
Kuga--Satake construction realizes this rational Hodge structure
inside $\operatorname{End} H^1(B,\bQ)$ for a complex abelian
variety $B$ \cite[\S\S3.1--3.4]{MPK3}. To ensure the hyperbolic
plane hypothesis in that reference, write $q$ for the symmetric
pairing of signature $(n,2)$ and choose a rational $v$ with
$q(v,v)<0$. Add an orthogonal $(0,0)$-line generated by $w$ with
$q(w,w)=-q(v,v)$. Then $v+w$ and $(v-w)/(2q(v,v))$ are isotropic
with mutual pairing one. Take their integral span plus an even
lattice in the rational orthogonal complement. The enlarged
structure has signature $(n+1,2)$ and the original one is a Hodge
summand.
Theorem~\ref{thm:transfer} gives the result.
The polarization line in full degree two of a K3 family is constant.
\end{proof}
\subsection{An explicit full-dimensional K3 case}
\begin{cor}\label{cor:k}
Take the primitive degree-two variation of a smooth polarized K3
family, with connected monodromy the full special orthogonal group of
the $21$-dimensional primitive space. Assume the period map is
submersive at the chosen mark. Every strict relative drop as in
Theorem~\ref{thm:transfer} yields, uniformly for $1\le D\le X^{1/3}$,
\[
 \sum_{\substack{X/D<p\le X\\\nu_p(Y;R)\le p+c_Y}}\pp
              \ \ge\ \tfrac12\log D-O(1).
\]
In particular $B=2$ works and is optimal for arbitrary observations.
For a nonzero prescribed primitive horizontal vector, or its
projective coordinates on a regular chart, one can take $c_Y=0$.
If the initial vector is nonisotropic, $\nu_p(Y;R)=p$ for every
sufficiently large prime.
\end{cor}
\begin{proof}
Twist to weight zero. The cocharacter on the primitive space has
three weight spaces of dimensions $1,19,1$ in weights $1,0,-1$.
The adjoint Lie algebra is its exterior square. Thus $r=19$ and its
weight-zero-or-higher filtration is the parabolic stabilizing the
Hodge line. The corresponding flag varieties are identified. The
group is adjoint of type $B_{10}$, with trivial diagram automorphisms.

In the proof of Theorem~\ref{thm:transfer} the central isogeny identifies the lifted adjoint variation
with this one. The projected flag of the abelian variation in its
flat frame is exactly the original adjoint flag, up to a constant
identification. Indeed the second orbit coordinate was held fixed,
the lifted generic point generates the chosen Mumford--Tate group,
and projection of the lifted Hodge homomorphism gives the original
one. Finite \'etale passage preserves submersivity at the mark.
Proposition~\ref{prop:jet} gives $J=1$ and the fixed-node
estimate gives the stated bound. In comparison, the exterior-power
test alone would give $J=38$ and $B=39$.

Let $W$ be the rational standard orthogonal space, and $\rho$
the standard representation of $M=M^{\ad}=\operatorname{SO}(W)$.
We justify the test with no loss for a vector or a line. On the
adapted chart for the lifted abelian scheme, let $\pi_A:T\to
M^{\ad}$ be the projection and write $P_A$ in the adapted frame.
The fundamental matrix on the common adjoint factor in its
induced frame is $\operatorname{Ad}(\pi_A(P_A))$. Indeed the
identified Lie ideal of $J$ is preserved by $T$ and hence by
$P_A$. The initial change between the Betti and adapted frames,
after comparison, lies in $T$ and acts there by the same adjoint
action. The standard representation is a summand of
$\mathfrak m^{\otimes 10}$. In fact $\mathfrak m\simeq\bigwedge^2 W$
and exterior multiplication, split by antisymmetrization, gives
$\bigwedge^{20}W\simeq W$ by the form and a volume element.
Thus $\rho(\pi_A(P_A))$ is a fundamental matrix on a regular-singular
summand whose local system is the primitive one. By regular-singular
Riemann--Hilbert there is a regular invertible algebraic gauge $g$
near the mark with
\[
       P_V(t)=g(t)\rho(\pi_A(P_A(t)))g(0)^{-1}.
\]
At the mark this identifies the two forms up to a nonzero scalar,
by irreducibility and dense monodromy.

For $Y=P_Vv$, or its regular projectivization, the projective
test for $u=g(0)^{-1}v$ uses only the inverse gauge and division
by a unit component. After a fixed enlargement this preserves
every integral prefix. Use the standard representation in
Proposition~\ref{prop:short}, whose proof works for every
irreducible adjoint-group representation. Its least space is an
isotropic line. All types are active, so if $u$ is nonisotropic,
keeping its norm a unit in the specialization makes the incidence
impossible in characteristic zero. Thus every sufficiently large
prime fails through degree $p$. Otherwise the fixed-node argument
still gives the half-weight bound. Neither a nonzero vector nor
a line has finite monodromy orbit by connectedness and irreducibility,
so these observations are transcendental.

For completeness the horizontal Taylor recursion is integral
through degree $p-1$ away from a fixed finite set over a spread
of the connection and initial values. The same holds for a
regular projective normalization. To descend this assertion to the given $R$, proceed as follows.
A finite-type extension domain $R'$ containing the data is
faithfully flat over $R$ after localizing both at some nonzero
$b\in R$, by generic freeness and constructibility of the image.
Thus $p^a R'[1/b]\cap R[1/b]=p^a R[1/b]$. Clear integer
denominators of the individual coefficients in $R_\bQ$, then
use the intersection identity in Section~\ref{sec:par} to descend
the prefix. This proves the stated equality for nonisotropic
initial vectors. Finally $t_1 P_Vv$ is still transcendental and
algebraic over the period field but integral through $p$ at all
large primes. This excludes $B=1$ for unrestricted observations.
\end{proof}

\emph{Examples.} Take a connected component at sufficiently small
level in the moduli of primitively polarized K3 surfaces and a smooth
\'etale scheme chart with the family
\cite[Lemma 3.2.4 and Theorem 6.2.2]{Rizov1}. With compatible
levels the period map is an open immersion on the moduli space
\cite[Proposition 2.10]{Rizov2}. For the identification of the
primitive local system see \cite[Propositions 4.2--4.3 and
Corollary 4.15]{MPK3}. Loops on the open image surject onto the
arithmetic group by general position, and passage to a dominant
\'etale chart retains a finite-index image. Borel density
\cite[Theorem 3.7]{MilneModuli} gives the full connected group.
A smooth quartic gives a degree-four example, its hyperplane
class being primitive by evenness of the K3 lattice.

\section*{AI use declaration}
OpenAI Codex (GPT-6) was used throughout Sections 1--9 for
mathematical development, proof construction and revision,
literature comparisons and typesetting. The text is primarily
AI-generated. AI contributions include the interpolation and
rank arguments in Sections 2--4, the differential-field and
specialization arguments in Sections 5--6, the crystalline and
Jacobian tests in Sections 6--7, the flag and frequency arguments
and elliptic computation in Section 8, and the transfer and K3
applications in Section 9. AI systems also checked arguments and
references. Human review covered parts of the work. The proofs
have not been formally verified.

\end{document}